\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,left=30mm,right=30mm,top=29mm,bottom=30mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{iftex}
\ifPDFTeX\else
  \usepackage[no-math]{fontspec}
\fi
\usepackage{xcolor}
\definecolor{navy}{RGB}{20,55,91}
\usepackage[unicode,colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={An arithmetic dichotomy for the Hausdorff dimension of the critical almost Mathieu spectrum},
  pdfsubject={Spectral theory of quasiperiodic Jacobi operators},pdfdisplaydoctitle=true}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newtheorem{example}[thm]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}
\newcommand{\LL}{\mathcal L}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\aux}{\mathfrak D}
\newcommand{\poly}{\mathcal P}
\DeclareMathOperator{\Ran}{Ran}
\newcommand{\dm}{\dim_{\mathrm H}}
\newcommand{\spc}{\Sigma_\alpha}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\newcommand{\Jp}{J_0^+}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\tdist}[1]{\lVert #1\rVert_{\T}}
\newcommand{\trp}{^{\mathsf T}}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\tr}{tr}
\allowdisplaybreaks[1]
\title[Dimension of the critical almost Mathieu spectrum]
{An arithmetic dichotomy for the Hausdorff dimension of the critical almost Mathieu spectrum}
\author{Jie CAO}
\address[J. Cao]{Center for Applied Mathematics, KL-AAGDM, Tianjin University, Tianjin 300071, P. R. China.}
\email{jcao@tju.edu.cn}
\date{}
\begin{document}
\begin{abstract}
The spectrum $\Sigma_\alpha$ of the critical almost Mathieu operator
has positive Hausdorff dimension if and only if the geometric means
of the partial quotients of the irrational frequency $\alpha$ are
bounded. We give a proof of this dichotomy, also stated by Y.~Wang,
and sharpen the general upper bound. Let $q_n$ be the continued
fraction denominators of $\alpha$ and set
$K=\limsup_{n\to\infty}n^{-1}\log q_n$. By estimating the lengths
and the number of components of nested spectral covers, we obtain
\[
 K\dim_H\Sigma_\alpha\le 2\log K-\log\log K+O(1)
 \qquad (K\to\infty)
\]
uniformly over frequencies with finite $K$. The same covering
estimate gives zero Hausdorff dimension when $K=\infty$, a condition
that characterizes full upper box dimension of Sturmian spectra at
large coupling. For finite $K$ we prove the lower bound $c/(c+K)$
with an absolute constant $c>0$, extending the almost sure result
of Qu and P.~Wang to individual frequencies. In connection with a
question of Helffer, Liu, Qu and Zhou, we exhibit frequencies for
which the arithmetic means of the partial quotients tend to infinity
while the spectrum has positive Hausdorff dimension.
\end{abstract}
\maketitle
\markboth{Dimension of the critical almost Mathieu spectrum}
{Dimension of the critical almost Mathieu spectrum}

\section{Introduction and main results}\label{sec:intro}

\subsection{The almost Mathieu operator}
The almost Mathieu operator (AMO) on $\ell^2(\Z)$ is defined by
\begin{equation}\label{eq:amo}
  (H_{\lambda,\alpha,\theta}\varphi)_j
  =\varphi_{j+1}+\varphi_{j-1}+2\lambda\cos\bigl(2\pi(\theta+j\alpha)\bigr)\varphi_j,
\end{equation}
where $\lambda>0$ is the coupling constant, $\alpha\in(0,1)\setminus\Q$
is the frequency and $\theta\in\T=\R/\Z$ is the phase.

The AMO has its origins in Peierls' 1933 study of the
diamagnetism of conduction electrons \cite{Peierls}. In 1955, Harper \cite{Harper}
used the Peierls substitution to derive a tight-binding equation for
an electron in a crystal subject to a uniform magnetic field.
For a square lattice in a perpendicular field, take the hopping
amplitudes along the two axes to be $1$ and $\lambda$. In the Landau
gauge, a partial Fourier transform in the second coordinate reduces
the problem to \eqref{eq:amo}. The two hopping terms in that direction
give $\lambda e^{\pm 2\pi\mathrm i(\theta+j\alpha)}$, whose sum is the
cosine potential. Here $\alpha$ is the flux per plaquette in units of
the flux quantum and $2\pi\theta$ is the transverse quasimomentum.
For equal hopping amplitudes, plotting the spectrum as a function
of the flux gives the Hofstadter butterfly \cite{Hofstadter}.

Since translation by one site induces rotation of the phase by
$\alpha$, minimality of this rotation and norm continuity in $\theta$
imply that the spectrum is independent of $\theta$. We denote it by
$\Sigma_{\lambda,\alpha}$. Aubry duality \cite{AA,AS} gives
\[
\Sigma_{\lambda,\alpha}
=\lambda\Sigma_{\lambda^{-1},\alpha}.
\]
Thus the subcritical and supercritical regimes, $0<\lambda<1$ and
$\lambda>1$, are dual to each other, and $\lambda=1$ is the
self-dual coupling.

For $0<\lambda<1$, the spectrum is purely absolutely continuous for every
irrational frequency and every phase \cite{AvilaAC}. For $\lambda>1$,
Jitomirskaya \cite{J99} proved Anderson localization for Diophantine
frequencies and Lebesgue almost every phase. At $\lambda=1$, the
spectrum is purely singular continuous for every irrational frequency
and every phase \cite{AK,J21}.

In all three regimes the spectrum is a Cantor set for every irrational
$\alpha$. This is the Ten Martini Problem, solved by Avila and
Jitomirskaya \cite{AJ}. For $\lambda\ne1$, every gap allowed by the
gap labelling theorem is open
\cite{AJ10,AYZ}. More precisely, for each $m\in\Z\setminus\{0\}$ there
is a bounded component of $\R\setminus\Sigma_{\lambda,\alpha}$ on
which the integrated density of states takes the value
$m\alpha\bmod 1$.

For the Hausdorff dimension, the starting point is the formula
\[
 |\Sigma_{\lambda,\alpha}|=4|1-\lambda|
\]
for the Lebesgue measure of the spectrum. Last \cite{Last} proved
this formula for frequencies with unbounded partial quotients, and
Avila and Krikorian \cite{AK} completed the proof for all irrational
frequencies. Thus $\dm\Sigma_{\lambda,\alpha}=1$ for $\lambda\ne1$.
At the critical coupling the spectrum
$\spc:=\Sigma_{1,\alpha}$ has zero Lebesgue measure for every
irrational frequency. We ask for which frequencies its Hausdorff
dimension is positive.

\subsection{Previous results at criticality}
Let $p_n/q_n$ denote the convergents of $\alpha$. Using periodic
approximations, Last \cite{Last} obtained the upper bound $1/2$
for frequencies admitting a subsequence along which
$q_n^4|\alpha-p_n/q_n|\to0$.
Becker, Jitomirskaya and Krasovsky
\cite[Theorem~1.1]{BJK} proved that
\[
 \dm\spc\le \tfrac12
\]
for every irrational $\alpha$. They subsequently established
finiteness of the $1/2$-dimensional Hausdorff measure
\cite[Theorem~1.1]{BJK2}.

Last and Shamis \cite{LS} proved that $\dm\spc=0$ on a dense
$G_\delta$ set of frequencies. The estimates of Avila, Last,
Shamis and Zhou \cite[Theorem~1]{ALSZ} imply the same conclusion
whenever
\begin{equation}\label{eq:beta}
 \beta(\alpha):=\limsup_{n\to\infty}\frac{\log q_{n+1}}{q_n}>0.
\end{equation}
For these frequencies the packing dimension of the spectrum is one
by Jitomirskaya and Zhang \cite[Corollary~4]{JZ}.

The first positive lower bounds were obtained by Helffer, Liu, Qu
and Zhou \cite{HLQZ}. Using the semiclassical analysis of Harper's
equation developed by Helffer and Sj\"ostrand \cite{HS}, they showed
that the set of frequencies $\alpha$ for which $\dm\Sigma_\alpha>0$
is dense and has positive Hausdorff dimension. They also obtained a
quantitative lower bound under a largeness assumption on the partial
quotients beyond an initial segment. In conjunction with their later
work \cite{HLQZ2}, this gives, for every $\varepsilon>0$, examples with
$0<\dm\Sigma_\alpha\le\varepsilon$.

More recently, Qu and P.~Wang \cite[Theorem~1.1]{QW} proved that there
is an absolute constant $d>0$ such that $\dm\Sigma_\alpha\ge d$ for
Lebesgue almost every $\alpha$. They proved this by establishing
H\"older continuity of the spectral measure at the boundary site of a
half-line Jacobi operator with spectrum $\Sigma_\alpha$. A key input
is that, for almost every $\alpha$, the indices at which the partial
quotients exceed a fixed large threshold have positive density.
Recent preprints of Liu, Lv, Qu and Wang \cite{LLQW} and of Zhan
\cite{Zhan} address Bellissard's conjecture on the almost sure
constancy of the dimension.

\subsection{An arithmetic criterion}
Condition \eqref{eq:beta} requires $q_{n+1}$ to be at least
exponential in $q_n$ along a subsequence. Much smaller increases
at successive steps can still make the denominators grow faster
than exponentially in $n$. To measure their cumulative growth,
write $\alpha=[0;a_1,a_2,\ldots]$ and put
\begin{equation}\label{eq:K}
 K(\alpha)=\limsup_{n\to\infty}\frac{\log q_n}{n},
 \qquad G_n(\alpha)=(a_1\cdots a_n)^{1/n}.
\end{equation}
All logarithms are natural. The denominator recurrence gives
\begin{equation}\label{eq:products}
 \prod_{j=1}^n a_j\le q_n\le
 \prod_{j=1}^n(1+a_j)\le 2^n\prod_{j=1}^n a_j .
\end{equation}
Thus $K(\alpha)<\infty$ precisely when the sequence $G_n(\alpha)$ is
bounded. Also $K(\alpha)\ge\log\varphi$, where
$\varphi=(1+\sqrt5)/2$, by comparison with the Fibonacci numbers.
If $\beta(\alpha)>0$, then $\log q_{n+1}\ge c_\alpha q_n$
infinitely often. Since $q_n$ grows at least exponentially, this
implies $K(\alpha)=\infty$. The converse fails, even for frequencies
of irrationality exponent two, as Example~\ref{ex:slow} shows.

\begin{samepage}
\begin{thm}\label{thm:main}
For every irrational $\alpha\in(0,1)$,
\begin{equation}\label{eq:dichotomy}
 \dm\spc>0
 \quad\Longleftrightarrow\quad K(\alpha)<\infty
 \quad\Longleftrightarrow\quad \sup_{n\ge1}G_n(\alpha)<\infty .
\end{equation}
More precisely, there are absolute constants $c,C_1>0$ such that,
for $K=K(\alpha)<\infty$,
\begin{equation}\label{eq:main}
 \frac{c}{c+K}\le \dm\spc
 \le \min\left\{\frac12,\,
    \frac{2\log(1+K)-\log\log(1+K)+C_1}{K}\right\}.
\end{equation}
If $K(\alpha)=\infty$, then $\dm\spc=0$.
\end{thm}
\end{samepage}

Yunkang Wang \cite[Theorem~1.1]{YW} states the dichotomy
\eqref{eq:dichotomy} and a lower bound of the same form as in
\eqref{eq:main}. His general upper bound for finite $K$ is
$K\dm\spc\le 2\log K+C$. Our estimate gives the additional term
$-\log\log K$ up to a bounded error, uniformly in $\alpha$ as
$K\to\infty$. In particular, $\dm\spc<2(\log K)/K$ for all
sufficiently large finite $K$. The two bounds in \eqref{eq:main}
still differ by a factor of order $\log K$ in this regime.

\begin{cor}\label{cor:qw}
For every $0<M<\infty$ the dimension is bounded below by $c/(c+M)$
on $\{\alpha:K(\alpha)\le M\}$.
In particular, for Lebesgue almost every $\alpha$,
\[
 \dm\spc\ge \frac{c}{c+\pi^2/(12\log 2)} .
\]
\end{cor}
\begin{proof}
The first assertion follows from \eqref{eq:main}. For the second,
apply L\'evy's theorem \cite{Levy}, which gives
$\lim_{n\to\infty}n^{-1}\log q_n=\pi^2/(12\log 2)$ almost everywhere.
\end{proof}

The second assertion recovers the almost sure lower bound of Qu
and P.~Wang \cite[Theorem~1.1]{QW}. The first also applies to every
frequency of bounded type. For instance, if $a_j\le A$ for all $j$,
we may take $M=\log(A+1)$ by \eqref{eq:products}.

\subsection{Arithmetic and geometric means}
In the preprint version of their 2019 paper, Helffer, Liu, Qu
and Zhou \cite[Remark~1.4]{HLQZ} conjectured that
\[
 A^*(\alpha):=\limsup_{n\to\infty}\frac1n\sum_{j=1}^n a_j
 =\infty
 \quad\Longrightarrow\quad \dm\spc=0 .
\]
The upper bound in Theorem~\ref{thm:main} proves this implication
when the geometric means are unbounded. The lower bound shows why
the hypothesis on the arithmetic means alone is insufficient.
Indeed, the almost sure result of Qu and P.~Wang already implies the
existence of counterexamples. For the Gauss measure $\nu$ one has
$\nu\{a_1\ge m\}=\log(1+1/m)/\log 2$, so $a_1$ has infinite mean.
Applying the ergodic theorem to $\min(a_1,M)$ and letting
$M\to\infty$ shows that the arithmetic means tend to infinity
for Lebesgue almost every frequency \cite{IK}. The next example
exhibits this phenomenon explicitly, even with a prescribed lower
bound on all the digits.

\begin{example}[Sparse large partial quotients]\label{ex:sparse}
Fix an integer $A\ge1$. For $\alpha_A=[0;A,A,\ldots]$ the
denominator recurrence gives
\[
 K(\alpha_A)=\log\rho_A,\qquad \rho_A=\frac{A+\sqrt{A^2+4}}2.
\]
Now let $\widetilde\alpha_A$ have digits $a_{2^k}=A\cdot4^k$ for $k\ge1$
and $a_j=A$ elsewhere. For $2^k\le n<2^{k+1}$ with $k\ge1$,
\[
 \frac1n\sum_{j=1}^n a_j\ge\frac{A\cdot4^k}{n}
 \ge A\cdot2^{k-1}\longrightarrow\infty.
\]
On the other hand, the denominator $q_n$ is a polynomial with
nonnegative coefficients of degree at most one in each digit,
by the recurrence. Multiplying one digit by a factor $t\ge1$
increases $q_n$ by a factor of at most $t$. Consequently
\[
 0\le\log q_n(\widetilde\alpha_A)-\log q_n(\alpha_A)
 \le \sum_{j=1}^k j\log 4=O((\log n)^2).
\]
Both frequencies therefore have the same value of $K$ and satisfy
the same lower bound $c/(c+\log\rho_A)$. For $A=1$ this is the bound for
the golden mean $\alpha_1=\varphi^{-1}$. Choosing $A$ large gives a
counterexample with every partial quotient above any prescribed threshold.
\end{example}

For $\alpha_A$, the lower bound in \cite[Theorem~1.3]{HLQZ} is of
order $(\log A)/A$, whereas \eqref{eq:main} gives a lower bound of
order $1/\log A$ for both frequencies in Example~\ref{ex:sparse}.
To compare the upper bounds, put $K_A=\log\rho_A=\log A+O(A^{-2})$.
For constant partial quotients, the asymptotic formula stated by
Y.~Wang \cite[Theorem~1.2]{YW} takes the form
\[
 K_A\dm\Sigma_{\alpha_A}
 =2\log K_A-\log\log K_A+O(1)\qquad(A\to\infty).
\]
Our upper bound agrees with this expansion through the second term
and applies unchanged to $\widetilde\alpha_A$, whose partial quotients
are unbounded.

\begin{example}[Zero dimension at irrationality exponent two]\label{ex:slow}
Let $\alpha=[0;1,2,3,4,\ldots]$. Then $q_n\ge n!$ and
$q_{n+1}\le(n+2)q_n$, so $K(\alpha)=\infty$ and $\beta(\alpha)=0$.
Theorem~\ref{thm:main} gives $\dm\spc=0$.
In fact, for each $\gamma>0$ one has $q_{n+1}\le q_n^{1+\gamma}$
for all sufficiently large $n$. If $q_n\le b<q_{n+1}$, the best
approximation property \eqref{eq:best} gives
\[
 \left|\alpha-\frac ab\right|
 \ge\frac{\|b\alpha\|_{\T}}{b}
 \ge\frac{1}{b(q_{n+1}+q_n)}
 \ge\frac{1}{2b^{2+\gamma}}
\]
for every $a\in\Z$ and all sufficiently large $b$. Since the
convergents approximate $\alpha$ to within $q_n^{-2}$, its
irrationality exponent is two.
\end{example}

\subsection{Comparison with Sturmian Hamiltonians}
There is a related dichotomy for the spectrum $\Sigma^{\rm St}_{\alpha,V}$
of the Sturmian Hamiltonian at large coupling. For $V\ge24$ the
results of Liu and Wen \cite{LW} and Liu, Qu and Wen
\cite[Theorem~1.1 and (5)]{LQW} give
\[
 \begin{aligned}
 \dim_{\rm H}\Sigma^{\rm St}_{\alpha,V}=1
 &\quad\Longleftrightarrow\quad \liminf_{n\to\infty}G_n(\alpha)=\infty,\\
 \overline{\dim}_{\rm B}\Sigma^{\rm St}_{\alpha,V}=1
 &\quad\Longleftrightarrow\quad \limsup_{n\to\infty}G_n(\alpha)=\infty .
 \end{aligned}
\]
Thus the same condition on the geometric means that forces full
upper box dimension in the Sturmian model forces zero Hausdorff
dimension at criticality in the almost Mathieu model.

\subsection{Outline of the proof}
We use the Jacobi representation of the critical almost Mathieu
operator described in Section~\ref{sec:prelim}. At phase zero the
off-diagonal coefficients are $b_j=2\sin(\pi j\alpha)$. Thus
$b_0=0$ and $|b_{q_{n-1}}|\asymp 1/q_n$ for $n\ge2$.

For the lower bound we adapt the half-line argument of Qu and
P.~Wang \cite{QW}. As in Y.~Wang \cite[Section~2]{YW}, we shorten
the interval about each return so that the local comparison applies
at every sufficiently large denominator. We take the interval of
half-length $q_{n-12}$ about $q_{n-1}$. By applying
\cite[Lemma~7.1]{QW} at an auxiliary frequency, we bound the norm
of the triangular matrix relating the two canonical solutions up to
$q_n$ by $Cq_n$. The factor $|b_{q_{n-1}}|$ compensates for this
growth, giving a fixed gain in the squared norm of the Dirichlet
solution at each return. Section~\ref{sec:measure} derives the lower
bound from a resolvent estimate for the endpoint spectral measure,
and Section~\ref{sec:solutions} proves the required bounds on the
solutions.

The two proofs of the upper bound use the polynomial identity of Li
and You \cite[Lemma~6.2]{LY} in different ways. For finite $K$,
Y.~Wang \cite[Sections~3 and~6--8]{YW} integrates polynomial filters
against the density of states measure to control the cost of a cover
by balls of radii comparable to $(q_n U_E(q_n))^{-1}$. Here $U_E(N)$
is the squared norm of the Dirichlet solution at energy $E$ on the
first $N$ sites.

We estimate $\sum_{B\in\mathcal B_n}|B|^s$ directly. The intervals
in $\mathcal B_n$ are the connected components of the union of two
families of eigenvalue ranges, obtained by varying the phase and
boundary terms at lengths $q_n$ and $q_{n+1}$. These covers are
nested (Section~\ref{sec:cover}).

At each earlier scale we select a family of auxiliary intervals.
For energies outside all the selected intervals, decay of the
eigenvectors at the endpoints bounds the total length of the
corresponding part of the cover (Section~\ref{sec:length}). To count
the components meeting the intersection of the auxiliary sets, we
use the polynomial identity to compare the mass of vectors in a
fixed spectral subspace on adjacent blocks
(Sections~\ref{sec:count} and~\ref{sec:poly}). Section~\ref{sec:classes}
combines the length and counting estimates in Theorem~\ref{thm:sum}
and deduces the upper bound for both finite and infinite $K$.
Appendices~\ref{sec:commutator} and~\ref{sec:cot} contain the proofs
of the boundary commutator identity and the weighted cotangent
estimate, respectively.

\smallskip
{\bf Use of AI tools.} 
The results presented in this article were completed under my supervision and with the assistance of ChatGPT-6.3 Astra and Codex (OpenAI). In particular, I would like to note that my main conclusions are similar to those of Wang \cite{YW}; however, the proof strategies in the two articles are entirely different (especially regarding the upper bound on the dimension of the spectrum). In addition, the lower bound on the dimension of the spectrum has been thoroughly verified and checked.
\section{Continued fractions and the Jacobi representation}\label{sec:prelim}

We fix $\alpha\in(0,1)\setminus\Q$ throughout. The letter $C$
denotes an absolute constant whose value may change. The implicit
constants in $\lesssim$ and $\asymp$ are absolute unless otherwise
indicated. We write $\|x\|_{\T}$ for the distance from $x$ to $\Z$.
Intervals of sites consist of their integer points. We denote the
restriction of a sequence $w$ to $I$ by $w_I$ and set
$w^{[N]}=(w_0,\ldots,w_{N-1})\trp$. We use the Euclidean norm for
vectors and the induced operator norm for matrices. The
Hilbert--Schmidt norm is denoted by $\|\cdot\|_{\HS}$.

\subsection{Continued fractions}
We use the usual convention $F_0=0$, $F_1=1$ for the Fibonacci
numbers. For the convergents, we take $p_{-1}=q_0=1$ and
$p_0=q_{-1}=0$, so for $n\ge0$
\begin{equation}\label{def-q-n}
  p_{n+1}=a_{n+1}p_n+p_{n-1},\qquad
q_{n+1}=a_{n+1}q_n+q_{n-1}.
\end{equation}
In particular, $q_n\ge F_{n+1}$. Put $\delta_n=q_n\alpha-p_n$
and $d_n=|\delta_n|$.
Writing $\xi_{n+1}=[a_{n+1},a_{n+2},\ldots]$, we have
\[
\alpha=\frac{p_n\xi_{n+1}+p_{n-1}}{q_n\xi_{n+1}+q_{n-1}},
\qquad
\delta_n=\frac{(-1)^n}{q_n\xi_{n+1}+q_{n-1}} .
\]
It follows that
\begin{equation}\label{eq:d}
  \frac1{q_{n+1}+q_n}<d_n<\frac1{q_{n+1}},\qquad
  d_{n-1}=a_{n+1}d_n+d_{n+1}\quad(n\ge1).
\end{equation}
We will use the best approximation property in the form
\begin{equation}\label{eq:best}
  0<|m|<q_n\quad\Longrightarrow\quad
  \tdist{m\alpha}\ge d_{n-1}>\frac1{2q_n}\qquad(n\ge1).
\end{equation}
To see the first inequality in \eqref{eq:best}, it suffices to take
$0<m<q_n$. Write $(m,l)$, $l\in\Z$, in the unimodular basis
$(q_{n-1},p_{n-1}),(q_n,p_n)$. If the second coefficient vanishes,
the first is a positive integer. Otherwise the two coefficients have
opposite signs. Since $\delta_{n-1}$ and $\delta_n$ also have opposite
signs, in both cases $|m\alpha-l|\ge d_{n-1}$.

\subsection{The Jacobi family}
For $j\in\Z$ and $x\in\R$ set
\[
 b_j(x)=2\sin\pi(x+j\alpha),\qquad b_j=b_j(0).
\]
Let $J_x$ be the Jacobi matrix on $\ell^2(\Z)$ with these bonds.
The chiral transformation of Becker, Jitomirskaya and Krasovsky
\cite[Theorem~7.11]{BJK} gives
\begin{equation}\label{eq:chiral}
 \sigma(J_x)=\spc,\qquad
 (J_xv)_j=b_j(x)v_{j-1}+b_{j+1}(x)v_{j+1},\qquad x\in\R .
\end{equation}
We include a moment argument to specify the frequency convention.
Let $(Sv)_j=v_{j+1}$ and let $V_\theta$ and $D_x$ be multiplication by
$e^{2\pi\ii(\theta+j\alpha)}$ and $e^{\pi\ii(x+j\alpha)}$, respectively.
Set $U_x=-\ii D_xS^{-1}$ and $W_x=\ii D_x^{-1}S^{-1}$. Then
\[
 \begin{aligned}
 H_{1,\alpha,\theta}&=S+S^*+V_\theta+V_\theta^*,&
 SV_\theta&=e^{2\pi\ii\alpha}V_\theta S,\\
 J_x&=U_x+U_x^*+W_x+W_x^*,&
 U_xW_x&=e^{2\pi\ii\alpha}W_xU_x .
 \end{aligned}
\]
The second commutation relation follows from
$U_xW_x=e^{\pi\ii\alpha}S^{-2}$ and $W_xU_x=e^{-\pi\ii\alpha}S^{-2}$.
Expand any power of either operator into words and commute the first
generator to the left. The scalar multiplier of each word is the same in
the two expansions. The diagonal entry at site zero of $S^rV_\theta^s$,
averaged over $\theta\in[0,1]$, vanishes unless $r=s=0$.
For $U_x^rW_x^s$, a nonzero diagonal entry requires $r+s=0$, and averaging
over $x\in[0,2]$ with measure $\dd x/2$ also requires $r-s=0$.
The surviving words have diagonal entry one after the scalar multiplier
has been factored out. The two averaged spectral measures at site zero
therefore have identical moments and coincide by compact support.

For either family the spectrum is phase independent by covariance and
norm continuity, using the phase circle $\R/2\Z$ for $J_x$. The support
of the averaged measure equals this common spectrum. Indeed, if a
nonnegative continuous function has zero integral against the averaged
measure, the corresponding diagonal entry at zero is zero at every phase
by continuity. Translation gives the same conclusion at every site.
Positivity then makes the entire operator obtained by functional calculus
zero. Applying this observation to functions supported in open intervals
proves the assertion about supports, and hence \eqref{eq:chiral}.

At $x=0$ the bond joining $-1$ to $0$ vanishes. Write $\Jp$ for
the restriction of $J_0$ to $\ell^2(\Z_{\ge0})$. Since $b_{-j}=-b_j$,
reflection about $-1/2$ carries the other restriction to $-\Jp$.
Multiplication by $(-1)^j$ conjugates $-\Jp$ to $\Jp$. Hence
\begin{equation}\label{eq:half}
 \sigma(\Jp)=\sigma(J_0)=\spc .
\end{equation}
For $M\ge1$ denote by $B_M(x)$ the compression of $J_x$ to $[0,M)$.
In particular $B_M(0)$ is the compression of $\Jp$ to its first $M$
sites. These same matrices will enter the two proofs.

\section{A boundary spectral measure and the lower bound}\label{sec:measure}

Let $\mu_\alpha$ be the spectral measure of $\Jp$ at the first
coordinate vector $e_0$. Thus for every bounded Borel function $f$,
\[
 \langle e_0,f(\Jp)e_0\rangle=\int f(E)\,\dd\mu_\alpha(E),
\]
where the inner product is linear in the second argument.
Since $b_j\ne0$ for every $j\ge1$, the Jacobi recurrence makes
$e_0$ cyclic. By \eqref{eq:half},
\begin{equation}\label{eq:support}
 \mu_\alpha(\R)=1,\qquad \supp\mu_\alpha=\spc.
\end{equation}
We estimate this single spectral measure at all energies and radii.

\subsection{The canonical solutions}
For $z\in\C$ define $u(z)$ and $v(z)$ by
\begin{equation}\label{eq:uv}
  \begin{aligned}
    &u_0(z)=1,\quad u_1(z)=z/b_1,\qquad
    v_0(z)=0,\quad v_1(z)=1/b_1,\\
    &b_{j+1}w_{j+1}+b_j w_{j-1}=zw_j,\qquad j\ge1,\quad w=u,v.
  \end{aligned}
\end{equation}
In the sense of formal solutions, $(\Jp-z)u=0$ and
$(\Jp-z)v=e_0$. For $E\in\R$ put
\[
U_E(N)=\norm{u^{[N]}(E)}^2
=\sum_{j=0}^{N-1}|u_j(E)|^2.
\]
To vary the frequency while keeping the phase zero, write
$\widehat b_m(\omega)=2\sin(\pi m\omega)$, so that
$\widehat b_m(\alpha)=b_m$. For irrational $\omega$ and
$0\le i,j<N$ we use the triangular matrix of Qu and Wang
\cite[(3.4)--(3.6)]{QW},
\begin{equation}\label{eq:H}
  H^{[N]}_{ij}(\omega)=
  \begin{cases}
    \displaystyle\frac{(-1)^{(i-j-1)/2}}{\widehat b_{(i+j+1)/2}(\omega)},
    & i>j\ \text{and }i-j\ \text{odd},\\[5pt]
    0,&\text{otherwise}.
  \end{cases}
\end{equation}
We abbreviate $H^{[N]}(\alpha)$ to $H^{[N]}$.

\begin{lem}[{\cite[Lemma~3.1]{QW}}]\label{lem:canonical}
  For $z=E+\ii r$, $E,r\in\R$, and $N\ge1$, we have
  \begin{equation}\label{eq:canon}
    \norm{u^{[N]}(z)}^2\ge U_E(N),\qquad
    v^{[N]}(z)=H^{[N]}u^{[N]}(z).
  \end{equation}
  Moreover, $b_j(u_{j-1}v_j-u_jv_{j-1})=1$ for $j\ge1$.
\end{lem}

\begin{proof}
  For $j\ge1$, $u_j(z)=\det(zI-B_j(0))/(b_1\cdots b_j)$. The formula follows
  by expanding the determinant along the last row. The zeros are real,
  so $|u_j(E+\ii r)|\ge |u_j(E)|$.

  For the matrix identity let $H_{ij}$ be given by \eqref{eq:H} for all
  $i,j\ge0$, and set $w_i=\sum_{j<i}H_{ij}u_j$. Then $w_0=0$ and
  $w_1=1/b_1$. For $i\ge1$, insert \eqref{eq:uv} into
  $zw_i-b_iw_{i-1}-b_{i+1}w_{i+1}$. The coefficient of $u_j$ is
  \[
  b_{j+1}H_{i,j+1}+b_jH_{i,j-1}-b_iH_{i-1,j}-b_{i+1}H_{i+1,j},
  \]
  where entries with a negative index are zero. This vanishes by
  triangularity or parity if $j>i$ or $i-j$ is odd. For $j=i$ the
  two nonzero terms cancel. If $i-j=2l\ge2$ and $m=(i+j)/2$, the
  coefficient is
  \[
  (-1)^l\left(\frac{b_i+b_j}{b_m}
  -\frac{b_{i+1}+b_{j+1}}{b_{m+1}}\right)=0 ,
  \]
  since both quotients equal $2\cos(\pi l\alpha)$. Thus $w=v$ by
  uniqueness. Finally, the weighted Wronskian is constant by
  \eqref{eq:uv}, and its value at $j=1$ is one.
\end{proof}

\subsection{A finite-scale estimate}
Write $B(E,r)=(E-r,E+r)$. We keep the truncation length free in the
resolvent argument of \cite[Section~3]{QW}.

\begin{lem}\label{lem:measure}
  For every $E\in\R$, $r>0$ and $N\ge1$,
  \begin{equation}\label{eq:finite}
    \mu_\alpha(B(E,r))\le 4r\norm{H^{[N]}}+\frac{2}{U_E(N)}.
  \end{equation}
\end{lem}

\begin{proof}
  Put $z=E+\ii r$, $w=(\Jp-z)^{-1}e_0$ and
  $m(z)=w_0=\int (x-z)^{-1}\,d\mu_\alpha(x)$. The spectral theorem gives
  \begin{equation}\label{eq:poisson}
    \mu_\alpha(B(E,r))\le 2r\,\Im m(z),\qquad
    \norm{w}^2=\frac{\Im m(z)}{r}\le\frac{|m(z)|}{r}.
  \end{equation}
  Indeed, the integrand in $r\Im m(z)$ is at least $1/2$ on $B(E,r)$.
  Since $w-v(z)$ solves the homogeneous equation including the boundary
  condition at zero, $w=v(z)+m(z)u(z)$ coordinatewise. By
  Lemma~\ref{lem:canonical} and the second inequality of \eqref{eq:poisson}, we have
  \[
  |m(z)|\,\norm{u^{[N]}(z)}
  \le \sqrt{|m(z)|/r}+\norm{H^{[N]}}\,\norm{u^{[N]}(z)} .
  \]
  Dividing by $\norm{u^{[N]}(z)}\ge\sqrt{U_E(N)}\ge1$ gives
  \[
  |m(z)|\le \norm{H^{[N]}}+\sqrt{\frac{|m(z)|}{rU_E(N)}}
  \le \norm{H^{[N]}}+\frac{|m(z)|}{2}+\frac{1}{2rU_E(N)} .
  \]
  Rearranging and using the first inequality in \eqref{eq:poisson}
  gives \eqref{eq:finite}.
\end{proof}

We shall use \eqref{eq:finite} at $N=q_n$. The two estimates needed
there are uniform over all irrational frequencies.

\begin{prop}\label{prop:matrix}
  There is an absolute constant $C_H>0$ such that
  \begin{equation}\label{eq:matrix}
    \norm{H^{[q_n]}(\alpha)}\le C_H q_n
    \qquad(n\ge1).
  \end{equation}
  In fact, if $q_{n-1}<N\le q_n$, then
  $q_n/(2\pi)\le\norm{H^{[N]}(\alpha)}\le C_H q_n$.
\end{prop}

\begin{prop}\label{prop:growth}
  There are absolute constants $c,c_{\rm g}>0$ such that, for every $E\in\R$,
  \begin{equation}\label{eq:growth}
    U_E(q_n)\ge c_{\rm g} e^{cn}\qquad(n\ge1).
  \end{equation}
\end{prop}

\subsection{From growth to dimension}
We prove both propositions in Section~\ref{sec:solutions}.
The exponent $c$ in \eqref{eq:growth} will be the constant
in the lower bound of Theorem~\ref{thm:main}.
Combining Lemma~\ref{lem:measure} with Propositions~\ref{prop:matrix}
and~\ref{prop:growth} at $N=q_n$ yields, for every irrational $\alpha$,
\begin{equation}\label{eq:allr}
  \sup_{E\in\R}\mu_\alpha(B(E,r))
  \le C\inf_{n\ge1}\bigl(rq_n+e^{-cn}\bigr),\qquad r>0 ,
\end{equation}
where $C$ and $c$ are absolute.

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
Suppose $K=K(\alpha)<\infty$. Given $\varepsilon>0$, we have
  $q_n\le e^{(K+\varepsilon)n}$ for all sufficiently large $n$.
  For small $r>0$ choose
  \[
  n=\left\lfloor\frac{\log(1/r)}{K+c+\varepsilon}\right\rfloor,
  \qquad s_\varepsilon=\frac{c}{K+c+\varepsilon}.
  \]
  Then $rq_n\le r^{s_\varepsilon}$ and
  $e^{-cn}\le e^c r^{s_\varepsilon}$. It follows from \eqref{eq:allr}
  that
  \begin{equation}\label{eq:holder}
    \mu_\alpha(B(E,r))\lesssim_{\alpha,\varepsilon} r^{s_\varepsilon}
    \qquad\forall E\in\R,\ 0<r\le1,
  \end{equation}
  where we used $\mu_\alpha(\R)=1$ to include the remaining radii.
  For any countable cover of $\spc$ by balls $B(E_j,r_j)$
  of radii at most one, \eqref{eq:support} and \eqref{eq:holder} give
  \[
  1\le\sum_j\mu_\alpha(B(E_j,r_j))
  \lesssim_{\alpha,\varepsilon}\sum_j r_j^{s_\varepsilon}.
  \]
  Hence $\dm\spc\ge s_\varepsilon$. Letting $\varepsilon$ decrease
  to zero proves the lower bound in \eqref{eq:main}.
\end{proof}

\begin{rem}\label{rem:endpoint}
For fixed $\alpha$ with $K(\alpha)<\infty$, the estimate \eqref{eq:holder}
  holds at every exponent $0<s<c/(c+K(\alpha))$. If, in addition,
  $q_n\le C_\alpha e^{K(\alpha) n}$ for all $n$, the same choice of $n$ with
  $\varepsilon=0$ gives the endpoint exponent. In particular, this applies
  to the golden mean. The H\"older bounds concern $\mu_\alpha$ in \eqref{eq:support}.

For fixed $c$, the exponent $c/(c+K(\alpha))$ is the supremum of the
  exponents $s\ge0$ for which the right-hand side of \eqref{eq:allr} is $O(r^s)$.
  Indeed, set $\Phi_\alpha(r)=\inf_{m\ge1}(rq_m+e^{-cm})$ and
  $r_n=e^{-cn}/q_n$. Then
  \[
  e^{-cn}\le \Phi_\alpha(r_n)\le 2e^{-cn}.
  \]
  For $m\le n$ the second summand is at least $e^{-cn}$, and for
  $m\ge n$ the first one is at least $e^{-cn}$. Thus
  $\Phi_\alpha(r)=O(r^s)$ for $s>0$ implies
  $s\log q_n\le (1-s)cn+O(1)$. In particular, when $K(\alpha)=\infty$,
  \eqref{eq:allr} alone yields no positive power law. We will estimate
  the dimension from above by covering the spectrum directly.
\end{rem}

\section{Estimates for the canonical solutions}\label{sec:solutions}

\subsection{The triangular matrix at a convergent denominator}\label{sec:matrix}
Note that the largest index in a denominator in \eqref{eq:H} is $N-1$.
In particular, $b_q$ does not occur in $H^{[q]}$. This allows us to
compare two frequencies close to the same rational $p/q$, even when
their errors of approximation are very different.

\begin{lem}\label{lem:compare}
  Let $q\ge2$ and suppose that $x,y$ are irrational and satisfy
  \[
  \min\{\tdist{mx},\tdist{my}\}\ge\frac1{2q}
  \qquad(1\le m<q).
  \]
  Then
  \begin{equation}\label{eq:compare}
    \norm{H^{[q]}(x)-H^{[q]}(y)}\le2\pi q^3 |x-y|.
  \end{equation}
\end{lem}

\begin{proof}
  The $q$ points $0,x,\ldots,(q-1)x$ are pairwise $1/(2q)$-separated
  on $\T$. Represent them in $(-1/2,1/2]$ and order the points on each
  side of zero by increasing distance from zero. The $j$th point on
  either side has distance at least $j/(2q)$.
Since $|\widehat b_m(x)|=2|\sin(\pi mx)|\ge4\tdist{mx}$, we get
\begin{equation}\label{eq:squares}
 \sum_{m=1}^{q-1}|\widehat b_m(x)|^{-2}
 \le 2\sum_{j\ge1}\frac{q^2}{4j^2}\le q^2 .
\end{equation}
The same estimate holds for $y$.

The entries involving $\widehat b_m$ lie on the antidiagonal
$i+j+1=2m$. After the factor $1/\widehat b_m$ is removed, the
resulting matrix has at most one nonzero entry, equal to $\pm1$,
in each row and column. Its norm is at most one. Hence
\[
 \begin{aligned}
 \norm{H^{[q]}(x)-H^{[q]}(y)}
 &\le\sum_{m=1}^{q-1}
   \frac{|\widehat b_m(x)-\widehat b_m(y)|}
        {|\widehat b_m(x)\widehat b_m(y)|}\\
 &\le 2\pi q |x-y|\sum_{m=1}^{q-1}
   \frac1{|\widehat b_m(x)\widehat b_m(y)|}.
 \end{aligned}
\]
The last step uses the mean value theorem for $2\sin(\pi m x)$.
Cauchy--Schwarz and \eqref{eq:squares} prove \eqref{eq:compare}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:matrix}]
  We use the uniform estimate of Qu and Wang \cite[Lemma~7.1]{QW}.
  There is an absolute constant $\rho>0$ such that, for
  $0<p<q$, $(p,q)=1$ and $x\in(0,1)\setminus\Q$,
  \begin{equation}\label{eq:QWM}
    \left|x-\frac pq\right|\le\frac1{2048q^2}
    \quad\Longrightarrow\quad
    |\widehat b_q(x)|\,\norm{H^{[N]}(x)}\le\rho
    \qquad(1\le N\le 2q).
  \end{equation}
  The convergent $p_n/q_n$ need not approximate $\alpha$ to the
  accuracy required in \eqref{eq:QWM}. We apply the estimate at an
  auxiliary frequency.

Fix an irrational $\eta\in(0,1/2048)$ and put $p=p_n$, $q=q_n$.
For $q=1$ the matrix is zero. Otherwise $0<p<q$ and
\[
 \gamma=\frac pq+\frac{\eta}{q^2}\in(0,1)\setminus\Q.
\]
Since $|\widehat b_q(\gamma)|=2\sin(\pi\eta/q)\ge4\eta/q$,
\eqref{eq:QWM} gives
\begin{equation}\label{eq:aux}
 \norm{H^{[q]}(\gamma)}\le\frac{\rho q}{4\eta}.
\end{equation}
For $1\le m<q$, coprimality gives
\[
 \tdist{m\gamma}\ge \tdist{mp/q}-m\eta/q^2
 \ge (1-\eta)/q>1/(2q).
\]
By \eqref{eq:best}, $\tdist{m\alpha}>1/(2q)$ as well. Moreover
$|\alpha-\gamma|\le(1+\eta)/q^2$ by \eqref{eq:d}. Applying
Lemma~\ref{lem:compare} and \eqref{eq:aux}, we obtain
\[
 \norm{H^{[q]}(\alpha)}
 \le \norm{H^{[q]}(\gamma)}+2\pi q^3|\alpha-\gamma|
 \le\left(\frac{\rho}{4\eta}+2\pi(1+\eta)\right)q .
\]
This proves \eqref{eq:matrix} with an absolute constant.

For $q_{n-1}<N\le q_n$, compression gives the upper bound.
  The entry in row $q_{n-1}$ and column $q_{n-1}-1$ has modulus
  \[
  |b_{q_{n-1}}|^{-1}\ge (2\pi d_{n-1})^{-1}>q_n/(2\pi),
  \]
  which gives the lower bound.
\end{proof}

\begin{rem}
  The exclusion of the index $q_n$ is essential. As soon as
  $N=q_n+1$, the matrix contains $1/b_{q_n}$ and its norm is of order
  $q_{n+1}$. In particular, an estimate of order $N$ for arbitrary
  $N$ would fail at every frequency with unbounded partial quotients.
\end{rem}

\subsection{A local estimate of Qu and Wang}\label{sec:growth}
For $h\ge1$ write $D_h=[-h,h)\cap\Z$. By a solution on $D_h$
at phase $\vartheta$ we mean a vector satisfying
\begin{equation}\label{eq:windoweq}
  b_{j+1}(\vartheta)w_{j+1}+b_j(\vartheta)w_{j-1}=Ew_j,
  \qquad -h+1\le j\le h-2 .
\end{equation}
Thus no boundary condition is imposed at the two ends.
For real solutions define
$W_0(\phi,\psi)=\phi_0\psi_{-1}-\phi_{-1}\psi_0$.

\begin{lem}[{Qu and Wang \cite{QW}}]\label{lem:window}
  There is an absolute constant $\delta_*>0$ with the following property.
  Let $h\ge1$ be an integer and $0<\delta\le\delta_*$. Suppose that
  \begin{equation}\label{eq:separation}
    \tdist{m\alpha}\ge\delta\quad(0<|m|<h),
    \qquad 0<|\vartheta|<\delta/200 .
  \end{equation}
  If $\phi$ and $\psi$ are real solutions of \eqref{eq:windoweq} at the
  same energy $E\in\R$, then
  \begin{equation}\label{eq:localbound}
    |W_0(\phi,\psi)|\,U_E(h)\le\tfrac54\norm{\phi}\,\norm{\psi}.
  \end{equation}
\end{lem}

\begin{proof}
  This follows from \cite[Corollary~6.2 and Lemma~6.3]{QW}.
  Indeed, for $1\le j<h$,
  $\tdist{j\alpha\pm\vartheta}\ge\delta-|\vartheta|>0$.
  Thus $h$ is admissible in the terminology of \cite[Section~6]{QW}.
  Their Lemma~6.3 gives invertibility of the change of basis matrix
  $\Omega_h(\alpha;\vartheta)$ and bounds the norm of the bilinear form
  $\Delta_h(\alpha;\vartheta)$ in their equation (6.4) by $5/4$.
  Their inequality (6.5) now gives \eqref{eq:localbound}.
\end{proof}

The factor $U_E(h)$ in \eqref{eq:localbound} is computed at phase
zero, while the two local solutions have phase $\vartheta$. This
allows us to compare the mass near a return with the mass at the
origin.

\subsection{A return at every scale}
Fix an integer $L\ge3$. For $n\ge L+2$, write
\begin{equation}\label{eq:window}
  Q=q_n,\qquad q=q_{n-1},\qquad h=q_{n-L},\qquad I=[q-h,q+h).
\end{equation}
We have $q\ge 2h$ and $Q\ge q+h$ by the recurrence for the
denominators. In particular,
\begin{equation}\label{eq:increment}
  I\subset[h,Q),\qquad
  \norm{u_I(E)}^2\le U_E(Q)-U_E(h).
\end{equation}
Set $\vartheta=\delta_{n-1}$ and $\delta=d_{n-L-1}$.
The separation in \eqref{eq:separation} follows from \eqref{eq:best}.
To compare the phase with this separation, iterate \eqref{eq:d}
backwards. Since each partial quotient is at least one,
\begin{equation}\label{eq:fib}
  d_{n-L-1}\ge F_{L+1}d_{n-1}+F_Ld_n,\qquad
  \frac{|\vartheta|}{\delta}<\frac1{F_{L+1}}.
\end{equation}
We take $L=12$, so $F_{13}=233$ gives $|\vartheta|<\delta/200$.
Also $\delta<1/h\le1/F_{n-L+1}$ tends to zero uniformly in $\alpha$.
Hence the smallness condition on $\delta$ in Lemma~\ref{lem:window}
holds for all $n$ beyond an absolute index.

\begin{lem}\label{lem:translated}
  With $L=12$ in \eqref{eq:window}, for all sufficiently large $n$ and
  all $E\in\R$,
  \begin{equation}\label{eq:translated}
    \tfrac45 U_E(h)\le |b_q|\,\norm{u_I(E)}\,\norm{v_I(E)} .
  \end{equation}
  The threshold for $n$ is independent of $\alpha$ and $E$.
\end{lem}

\begin{proof}
  Let $\sigma=(-1)^{p_{n-1}}$. Following \cite[(6.10)]{QW}, define
  \[
  \phi_j=\sigma^j u_{q+j}(E),\qquad
  \psi_j=\sigma^j v_{q+j}(E),\qquad j\in D_h .
  \]
  Since $b_{q+j}=\sigma b_j(\vartheta)$ and $\sigma^2=1$, we have
  \[
  \begin{aligned}
    b_{j+1}(\vartheta)\phi_{j+1}+b_j(\vartheta)\phi_{j-1}
    &=\sigma^j\bigl(b_{q+j+1}u_{q+j+1}+b_{q+j}u_{q+j-1}\bigr)=E\phi_j
  \end{aligned}
  \]
  at each interior site of $D_h$. The same calculation applies to
  $\psi$, since $q+j\ge q-h+1\ge1$ and the source of $v$ is at zero.
  Lemma~\ref{lem:canonical} gives
  \[
  W_0(\phi,\psi)=\sigma^{-1}(u_qv_{q-1}-u_{q-1}v_q)
  =-\frac{\sigma}{b_q}.
  \]
  Since the change of signs preserves both norms, the conclusion
  follows from Lemma~\ref{lem:window} and \eqref{eq:fib}.
\end{proof}

\subsection{A fixed gain in mass}
\begin{proof}[Proof of Proposition~\ref{prop:growth}]
  Fix $E\in\R$ and use \eqref{eq:window} with $L=12$.
  Since $I\subset[0,Q)$, Lemma~\ref{lem:canonical} and
  Proposition~\ref{prop:matrix} imply
  \begin{equation*}
    \begin{aligned}
      |b_q|\,\norm{v_I}
      &\le |b_q|\,\norm{H^{[Q]}}\,\norm{u^{[Q]}}\\
      &\le 2\pi d_{n-1} C_H Q \sqrt{U_E(Q)}
      \le D\sqrt{U_E(Q)},\qquad D=2\pi C_H .
    \end{aligned}
  \end{equation*}
  Here $d_{n-1}Q<1$ by \eqref{eq:d}. For the other factor in
  \eqref{eq:translated} we retain the difference in \eqref{eq:increment}.
  It follows that
  \begin{equation}\label{eq:gain}
    \tfrac45 U_E(h)\le D\sqrt{U_E(Q)\bigl(U_E(Q)-U_E(h)\bigr)} .
  \end{equation}
  Since $U_E(h)\ge1$, the ratio $X=U_E(Q)/U_E(h)$ satisfies
  $X(X-1)\ge (4/(5D))^2$. There is therefore an absolute $\lambda_0>1$
  such that
  \begin{equation}\label{eq:recurrence}
    U_E(q_n)\ge\lambda_0 U_E(q_{n-12})\qquad(n\ge n_0),
  \end{equation}
  where $n_0\ge14$ is absolute. For $n\ge n_0$, let
  $m=\lfloor(n-n_0)/12\rfloor+1$. Iterating \eqref{eq:recurrence} gives
  \[
  U_E(q_n)\ge\lambda_0^m U_E(q_{n-12m})\ge\lambda_0^m,
  \]
  since $u_0=1$. As $m>(n-n_0)/12$, this proves \eqref{eq:growth}
  for $n\ge n_0$ with $c=(\log\lambda_0)/12$. Decreasing
  $c_{\rm g}$ if necessary covers the remaining indices uniformly.
\end{proof}

\begin{rem}
  The subtraction of $U_E(h)$ in \eqref{eq:gain} is essential. The coarser
  bound $\norm{u_I}^2\le U_E(Q)$ would give no strict gain. Only the
  disjointness of $I$ and $[0,h)$ enters the proof. Intervals associated
  with different returns need not be disjoint.
\end{rem}

\section{Nested spectral covers}\label{sec:cover}

We now turn to the upper bound. At every scale we cover $\spc$
by the eigenvalue ranges of matrices of two consecutive lengths.
The use of these two lengths goes back to
\cite[Proposition~7.3 and Theorem~7.11]{BJK}. We choose the phase and
boundary parameters so that the covers are nested.

\subsection{Two consecutive lengths}
For $M\ge1$ define the endpoint map and the associated boundary
perturbation by
\[
 \Gamma_M v=(v_0,\cdots,v_{M-1})^{\mathsf T},\qquad
 \Pi_M=\Gamma_M^*\Gamma_M,\qquad \Gamma_0=32\pi .
\]
In particular $\Pi_1=2$. For any self-adjoint matrix $H\in M_{n\times n}$, let $\{\lambda_k(H)\}_{k=1}^{n}$ be the eigenvalues in nondecreasing order, with multiplicities. For $n\ge0$ set
\begin{equation}\label{eq:bands}
\begin{aligned}
 J_{n,k}:&=\{\lambda_k(B_{q_n}(x)+y\Pi_{q_n}):
        |x|\le q_n^{-1},\ |y|\le\Gamma_0/q_n\},\\
 \sigma_n:&=\bigcup_{k=1}^{q_n}J_{n,k},\qquad
 \mathcal S_n:=\sigma_n\cup\sigma_{n+1}.
\end{aligned}
\end{equation}
Each $J_{n,k}$ is a compact interval, being the continuous image of a
compact connected rectangle. Let $\mathcal B_n$ denote the collection of
connected components of $\mathcal S_n$. In particular, overlapping
eigenvalue ranges contribute to the same component.
Adding an integer to $x$ either preserves all bonds or reverses all
their signs. The latter change is implemented by $v_j\mapsto(-1)^jv_j$
and leaves $\Pi_M$ invariant. Thus a block starting at $k$ may be
assigned any phase congruent to $x+k\alpha$ modulo one.

\subsection{Cutting at returns}
Throughout the proof of the upper bound, when passing from level
$i$ to level $i+1$ we use the abbreviations
\begin{equation}\label{eq:scale}
 p=p_i,\quad q=q_i,\quad A=a_{i+1},\quad Q=q_{i+1},\quad
 \delta=q\alpha-p,\quad h=q|\delta|.
\end{equation}
In particular $Q=Aq+q_{i-1}$ and
$\delta_{i+1}=A\delta+\delta_{i-1}$. By \eqref{eq:d},
\begin{equation}\label{eq:delta}
 \frac1{Q+q}<|\delta|<\frac1Q,\qquad
 \frac1{A+2}<h<\frac1A,\qquad \frac qQ\le2h .
\end{equation}

\begin{lem}\label{lem:split}
If $|x|\le1/q_{i+1}$, the sites of $B_{q_{i+1}}(x)$ can be partitioned into $a_{i+1}$
successive blocks of length $q_i$ and one block of length $q_{i-1}$ at
one end, omitted if its length is zero. The starting phases may all be
chosen in $[-1/q_i,1/q_i]$, and the absolute value of each bond between
blocks is at most $2\pi/q_i$.
\end{lem}
\begin{proof}
If $i=0$, then $q_i=1$, $q_{-1}=0$ and $q_{i+1}=a_{i+1}$. We take $a_{i+1}$ singleton
blocks and choose each starting phase in $[-1/2,1/2]$.

Suppose now that $i\ge1$. Since $q_{i+1}=a_{i+1}q_i+q_{i-1}$, we may place the
block of length $q_{i-1}$ at either end of $[0,q_{i+1})$. Moving the
starting site by $q_i$ changes the phase by $q_i\alpha=p_i+\delta_i$,
hence by $\delta$ modulo one. We place the short block so that
at each block start we can write the phase modulo one as $x+y$
with $xy\le0$ and $|y|\le1/q_i$. The desired bound then follows from
\[
 |x+y|\le\max\{|x|,|y|\}\qquad\text{whenever }xy\le0.
\]

\emph{Case 1. $x\delta_i\le0$.}
Place the short block on the right. The $q_i$-blocks start at $jq_i$
for $0\le j<a_{i+1}$, and the short block starts at $a_{i+1}q_i$. Thus all
starting phases have representatives
\[
 x+jq_i\alpha-jp_i=x+j\delta_i,\qquad 0\le j\le a_{i+1}.
\]
Since $x\cdot j\delta_i\le0$, the bound on $x$ and \eqref{eq:delta}
give
\[
 |x+j\delta_i|\le\max\{|x|,j|\delta_i|\}\le\frac{a_{i+1}}{q_{i+1}}\le\frac{1}{q_i}.
\]

\emph{Case 2. $x\delta_i>0$.}
Place the short block on the left. Its starting phase is $x$, with
$|x|\le1/q_{i+1}\le1/q_i$. The $q_i$-blocks now start at $q_{i-1}+jq_i$ for
$0\le j<a_{i+1}$. Subtracting the integer $p_{i-1}+jp_i$ from the phase
at such a site gives
\[
 x+(q_{i-1}+jq_i)\alpha-(p_{i-1}+jp_i)
 =x+\delta_{i-1}+j\delta_i.
\]
To estimate the shift $y_j=\delta_{i-1}+j\delta_i$, use
$a_{i+1}\delta_i=\delta_{i+1}-\delta_{i-1}$ to write
\[
 y_j=\left(1-\frac{j}{a_{i+1}}\right)\delta_{i-1}
          +\frac{j}{a_{i+1}}\,\delta_{i+1}.
\]
Note that $\delta_{i-1}$ and $\delta_{i+1}$ both have sign opposite to
$\delta_i$, and hence to $x$. By \eqref{eq:delta} at levels $i-1$
and $i+1$,
\[
 |\delta_{i-1}|<\frac1{q_i},\qquad
 |\delta_{i+1}|<\frac1{q_{i+2}}\le\frac{1}{q_i} .
\]
It follows that $|x+y_j|\le\max\{|x|,|y_j|\}\le1/q_i$.

Finally, every cut between sites $k-1$ and $k$ is the start of
the block on its right. The phase bound just proved therefore gives
$\|x+k\alpha\|_{\T}\le1/q_i$, also when $i=0$. The bond across this
cut satisfies
\[
 |b_k(x)|=2|\sin\pi(x+k\alpha)|
 \le 2\pi\|x+k\alpha\|_{\T}\le\frac{2\pi}{q_i}.\qedhere
\]
\end{proof}

\subsection{Nesting and the limiting set}
It is useful to allow two different lengths with the same bounds on
the parameters. Put $\mathcal Q_i=\{q_i,q_{i-1}\}\setminus\{0\}$ and
\begin{equation}\label{eq:family}
 \mathcal A_i:=\{B_Q(x)+y\Pi_Q:Q\in\mathcal Q_i,\
                    |x|\le1/q_i,\ |y|\le\Gamma_0/q_i\},\quad
 \mathcal T_i:=\bigcup_{H\in\mathcal A_i}\sigma(H).
\end{equation}
All of these spectral sets are finite unions of compact intervals.
In particular, $\mathcal T_0=\sigma_0=[-2\Gamma_0,2\Gamma_0]$.

\begin{prop}\label{prop:nested}
For every $i\ge0$ the two families of spectral sets satisfy
\begin{equation}\label{eq:nested}
 \mathcal S_{i+1}\subseteq\mathcal T_{i+1}
 \subseteq\mathcal S_i\subseteq\mathcal T_i .
\end{equation}
In particular, both families are decreasing, and
\[
 \bigcap_{i\ge0}\mathcal S_i=\bigcap_{i\ge0}\mathcal T_i=\spc .
\]
More precisely, for every $i\ge1$,
\[
 \spc\subseteq\mathcal S_i\subseteq\mathcal T_i
 \subseteq\{E\in\R:\dist(E,\spc)\le C/q_i\},
\]
where $C$ is absolute.
\end{prop}
\begin{proof}
Since $q_{i+1}\ge q_i$, \eqref{eq:family} gives
$\mathcal T_{i+1}\subseteq\mathcal S_i$ and
$\sigma_i\subseteq\mathcal T_i$. It remains to show that
$\sigma_{i+1}\subseteq\mathcal T_i$.

Let $H=B_{q_{i+1}}(x)+y\Pi_{q_{i+1}}$ with $|x|\le1/q_{i+1}$ and $|y|\le\Gamma_0/q_{i+1}$.
Partition $[0,q_{i+1})$ as in Lemma~\ref{lem:split}, with block lengths
$Q_j\in\mathcal Q_i$ and starting phases $|y_j|\le1/q_i$.
After the corresponding diagonal sign changes on the blocks, put
\[
 D=\bigoplus_j B_{Q_j}(y_j),\qquad P=\bigoplus_j\Pi_{Q_j}.
\]
Each cut at $k$ contributes at most
$(2\pi/q_i)(|v_{k-1}|^2+|v_k|^2)$ in absolute value to
$\langle v,(H-D)v\rangle$. Since $|y|\le\Gamma_0/q_i$ and $P$
counts both ends of each block, including singleton blocks, we obtain
\begin{equation}\label{eq:bracket}
 D-(\Gamma_0/q)P\le H\le D+(\Gamma_0/q)P .
\end{equation}
By the min--max principle, $\lambda_\ell(H)$ lies between the
endpoint values of the continuous function
$t\mapsto\lambda_\ell(D+tP)$ on $[-\Gamma_0/q_i,\Gamma_0/q_i]$.
Thus for some $t_\ell$ in this interval,
\[
 \lambda_\ell(H)=\lambda_\ell(D+t_\ell P)
 \in\bigcup_j\sigma\bigl(B_{Q_j}(y_j)+t_\ell\Pi_{Q_j}\bigr)
 \subseteq\mathcal T_i .
\]
This proves $\mathcal S_i\subseteq\mathcal T_i$ for every $i$,
and hence \eqref{eq:nested} holds.

For the limiting set we use the half-line operator from
\eqref{eq:half}. Given $E\in\spc=\sigma(\Jp)$ and $\varepsilon>0$,
choose a finitely supported unit vector $v$ with
$\|(\Jp-E)v\|<\varepsilon$ by Weyl's criterion and density.
Fix $i$ and take $m\ge i$ large enough that $[0,q_m)$ contains
the support of $v$. Since $B_{q_m}(0)$ is a compression of $\Jp$
and $\sigma(B_{q_m}(0))\subseteq\mathcal S_m\subseteq\mathcal S_i$,
\[
 \dist(E,\mathcal S_i)
 \le\dist\bigl(E,\sigma(B_{q_m}(0))\bigr)
 \le\|(\Jp-E)v\|<\varepsilon .
\]
As $\mathcal S_i$ is closed, $\spc\subseteq\mathcal S_i$.

Conversely, let $i\ge1$ and let $E$ be an eigenvalue of
$B_Q(x)+y\Pi_Q\in\mathcal A_i$. Extend a corresponding unit
eigenvector by zero to $\widetilde v$ on $\Z$. For either length
$Q$, \eqref{eq:d} gives $\|Q\alpha\|_{\T}<1/q_i$, so
$|b_0(x)|\le2\pi/q_i$ and $|b_Q(x)|\le4\pi/q_i$.
Only the two exterior bonds and the endpoint perturbation contribute
to the residual. Thus, by \eqref{eq:chiral} and $\|\Pi_M\|\le2$,
\[
 \dist(E,\spc)\le\|(J_x-E)\widetilde v\|
 \le |b_0(x)|+|b_Q(x)|+2|y|\le\frac{6\pi+2\Gamma_0}{q_i}.
\]
Since $q_i\to\infty$ and $\spc$ is closed, both intersections
equal $\spc$.
\end{proof}

\begin{rem}
The use of consecutive levels recalls the spectral covers for Sturmian
Hamiltonians \cite{DGLQ}. Here the intervals in \eqref{eq:bands} can
overlap. For example, $0\in\sigma_i$ at every level. If $q_i$ is odd,
this follows from the symmetry of the spectrum of $B_{q_i}(0)$ about
zero. If $q_i$ is even, $q_{i-1}$ is odd and $x=-\delta_{i-1}$ is an
allowed phase at which $b_{q_{i-1}}(x)=0$. The resulting two odd blocks
both have a zero eigenvalue. After taking connected components each
member of $\mathcal B_{i+1}$ lies in a unique member of $\mathcal B_i$.
\end{rem}

\section{The Hausdorff sum and the upper bound}\label{sec:classes}

The following estimate is the quantitative input for the upper bound.
Its dependence on $s$ is important when $K(\alpha)$ is large.

\begin{thm}\label{thm:sum}
There is an absolute constant $C_*\ge1$ such that for all $n\ge4$ and
$0<s<1$,
\begin{equation*}\tag{A}\label{eq:A}
 \sum_{B\in\mathcal B_n}|B|^s
 \le C_*^n q_n^{-s}
 \left(\frac{1+(\log q_n)/n}{s}\right)^{(1-s)n}.
\end{equation*}
\end{thm}

Fix $n\ge4$. We shall use the same auxiliary intervals in two ways.
Avoiding them gives a bound on total length. Meeting them at all
scales gives a bound on the number of components. We first state
these estimates and then combine them to prove \eqref{eq:A}.

\subsection{Auxiliary intervals}
At level $0\le i<n$ use \eqref{eq:scale}. Crossing a block of length
$q_i$ changes the phase by $\delta$ modulo one. Starting within $2/q_{i+1}$ of
an integer and moving $L\ge1$ such blocks in either direction keeps the
successive phases within $(2+L)/q_{i+1}\le4L/q_{i+1}$ of an integer. This motivates
the following intervals. Set $\Gamma=4\Gamma_0$, $b_i^*=\lfloor a_{i+1}/16\rfloor$
and, for $1\le L\le b_i^*$, define
\begin{equation}\label{eq:parent}
 \begin{aligned}
 r_L&=4L/q_{i+1},\qquad E_k=\lambda_k(B_{q_i}(0)),\\
 I_{i,k}(L)&=\{\lambda_k(B_{q_i}(x)+u\Pi_{q_i}):
                      |x|\le r_L,\ |u|\le\Gamma r_L\},\\
 \mathcal C_i(L)&=\bigcup_{k=1}^{q_i} I_{i,k}(L).
 \end{aligned}
\end{equation}
The notation $E_k$ suppresses the level $i$. These intervals contain
$E_k$ and increase with $L$. Since $r_L\le 1/(4q_i)$ and
$\Gamma r_L\le\Gamma_0/q_i$, they lie in $J_{i,k}$. Put
$\mathcal C_i(0)=\varnothing$ and $\mathcal C_i(L)=\R$ for $L>b_i^*$.

For $\mathbf{L}=(L_0,\ldots,L_{n-1})\in\Z_{\ge0}^n$ write
$|\mathbf{L}|_1:=\sum_{i<n}L_i$ and put
\[
 V_{\mathbf{L}}:=\mathcal S_n\setminus\bigcup_{i<n}\mathcal C_i(L_i),
 \qquad
 F_{\mathbf{L}}:=\mathcal S_0\cap\bigcap_{i<n}\mathcal C_i(L_i+1).
\]
Write $|G|$ for Lebesgue measure on the energy axis.

\begin{prop}[Total length]\label{prop:length}
For every $\mathbf{L}\in\Z_{\ge0}^n$, we have
\begin{equation*}\tag{L}\label{eq:length}
 |V_{\mathbf{L}}|\le C q_n^{-1}2^{-|\mathbf{L}|_1}.
\end{equation*}
\end{prop}

\begin{prop}[Number of components]\label{prop:number}
For every $\mathbf{L}\in\Z_{\ge0}^n$, we have
\begin{equation*}\tag{N}\label{eq:number}
 \#\{B\in\mathcal B_n:B\cap F_{\mathbf{L}}\ne\varnothing\}
 \le C^n\left(1+\frac{\log q_n}{n}\right)^n
             \prod_{i<n}(L_i+1).
\end{equation*}
\end{prop}

We prove \eqref{eq:length} in Section~\ref{sec:length} and
\eqref{eq:number} in Section~\ref{sec:count}.

\subsection{Combining length and number}
The nonempty sets $V_{\mathbf{L}}\cap F_{\mathbf{L}}$ partition $\mathcal S_n$.
Indeed, at each level the increasing family starts with the empty
set and ends with $\R$. Thus each $E\in\mathcal S_n$ determines
a unique $L_i$ for which
$E\in\mathcal C_i(L_i+1)\setminus\mathcal C_i(L_i)$.
For a component $B\in\mathcal B_n$ put
\begin{equation}\label{eq:depth}
 m(B)=\min\{|\mathbf{L}|_1:B\cap F_{\mathbf{L}}\ne\varnothing\}.
\end{equation}
The minimum exists by the partition property. In particular, if
$B$ meets a piece $V_{\mathbf{L}}\cap F_{\mathbf{L}}$, then $m(B)\le|\mathbf{L}|_1$.

\begin{proof}[Proof of Theorem~\ref{thm:sum}]
Splitting each component along the partition and applying
\eqref{eq:length}, we obtain
\begin{equation}\label{eq:weightL}
 \begin{aligned}
 \sum_{B\in\mathcal B_n}2^{m(B)/2}|B|
 &\le\sum_{\mathbf{L}}2^{|\mathbf{L}|_1/2}|V_{\mathbf{L}}\cap F_{\mathbf{L}}|\le\frac C{q_n}\left(\sum_{L\ge0}2^{-L/2}\right)^n
 \le\frac{C^n}{q_n}.
 \end{aligned}
\end{equation}

For the count, fix $B\in\mathcal B_n$ and choose a vector $\mathbf{L}^*$
attaining the minimum in \eqref{eq:depth}. For $0<z<1$, summing
independently in the $n$ coordinates gives
\[
 \sum_{\mathbf{L}\ge\mathbf{L}^*}z^{|\mathbf{L}|_1}
 =\prod_{i<n}\sum_{\ell=L_i^*}^{\infty}z^\ell
 =\prod_{i<n}\frac{z^{L_i^*}}{1-z}
 =\frac{z^{m(B)}}{(1-z)^n}.
\]
If $\mathbf{L}\ge\mathbf{L}^*$ coordinatewise, then
$F_{\mathbf{L}}\supseteq F_{\mathbf{L}^*}$ and hence $B$ meets $F_{\mathbf{L}}$.
We may therefore enlarge the sum to all vectors for which
$B\cap F_{\mathbf{L}}\ne\varnothing$. Summing over $B$ and reversing
the order of summation produces exactly the count in \eqref{eq:number}.
With $X_n=1+(\log q_n)/n$ we obtain
\begin{equation}\label{eq:weightN}
 \begin{aligned}
 \sum_B z^{m(B)}
 &\le (1-z)^n\sum_{\mathbf{L}} z^{|\mathbf{L}|_1}
       \#\{B\in\mathcal B_n:B\cap F_{\mathbf{L}}\ne\varnothing\}\\
 &\le (CX_n)^n(1-z)^n\sum_{\mathbf{L}}\prod_{i<n}\bigl((L_i+1)z^{L_i}\bigr)\\
 &=\left(CX_n(1-z)\sum_{\ell\ge0}(\ell+1)z^\ell\right)^n
 =\left(\frac{CX_n}{1-z}\right)^n.
 \end{aligned}
\end{equation}

To combine \eqref{eq:weightL} and \eqref{eq:weightN}, choose
$z=2^{-s/(2(1-s))}$ so that $2^{s/2}z^{1-s}=1$. The weights
then cancel for each $B$. H\"older's inequality with exponents
$1/s$ and $1/(1-s)$ gives
\[
 \begin{aligned}
 \sum_B|B|^s
 &=\sum_B\bigl(2^{m(B)/2}|B|\bigr)^s\bigl(z^{m(B)}\bigr)^{1-s}\\
 &\le\left(\sum_B 2^{m(B)/2}|B|\right)^s
      \left(\sum_B z^{m(B)}\right)^{1-s}.
 \end{aligned}
\]
Since $1-z\ge1-2^{-s/2}\ge (1-2^{-1/2})s$ by concavity, substitution
of \eqref{eq:weightL} and \eqref{eq:weightN} proves \eqref{eq:A}
with a constant independent of $s$.
\end{proof}

\subsection{The upper bound for the dimension}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
First, $\mathcal T_n$ covers $\spc$ by Proposition~\ref{prop:nested}.
It has at most $q_n+q_{n-1}\le2q_n$ components by \eqref{eq:family}.
Taking $G=\R$ in Lemma~\ref{lem:variation} below gives
$|\mathcal T_n|\le C/q_n$. For $1/2<s<1$, the sum of the $s$th
powers of the component lengths is at most
$(2q_n)^{1-s}(C/q_n)^s$ by H\"older's inequality. This tends to
zero, recovering the uniform bound $\dm\spc\le1/2$ of \cite{BJK}.

To use \eqref{eq:A}, put $x_n=(\log q_n)/n$ and choose $n_j\to\infty$
such that $x_{n_j}\to K=K(\alpha)$. For fixed $0<s<1$, we have
\[
 \sum_{B\in\mathcal B_n}|B|^s
 \le f_s(x_n)^n,\qquad
 \text{where}\ f_s(x)=C_*\frac{1+x}{s}e^{-sx}.
\]

If $K=\infty$, it is seen that $\limsup_j f_s(x_{n_j})=0$. There exists some $\rho<1$ such that for all large $j$, 
\[
\sum_{B\in\mathcal B_{n_j}}|B|^s\le\rho^{n_j}.
\]
This gives $\mathcal H^s(\spc)=0$ for any $s\in(0,1)$. Hence $\dm\spc=0$. 

If $0<K<\infty$, put
\[
 L=\log(1+K)\qquad\text{and}\quad
 s_K=\frac{2L-\log L+\log (2C_*)}{K}.
\]
Then we have
\[
 f_{s_K}(x_{n_j})\longrightarrow
 C_*\frac{1+K}{s_K}e^{-Ks_K}
 =\frac{L}{2(1+K)s_K}<\frac{K}{2(1+K)}<1.
\]
This gives $\mathcal H^{s_K}(\spc)=0$. Hence $\dm\spc\le s_K$. This proves the upper bound in
\eqref{eq:main}. Together with the lower bound proved in
Section~\ref{sec:measure} and \eqref{eq:products}, it gives
\eqref{eq:dichotomy}.
\end{proof}

\subsection{The distribution of component lengths}
\begin{cor}\label{cor:long}
Write $X_n=1+(\log q_n)/n$. For $n\ge4$ and $L>1$ one has
\begin{equation}\label{eq:long}
 \#\{B\in\mathcal B_n: |B|\ge q_n^{-L}\}\le (CLX_n^2)^n.
\end{equation}
In particular, along any subsequence on which $X_n\to\infty$,
this number is at most $q_n^{o(1)}$ for each fixed $L>1$.
\end{cor}
\begin{proof}
Multiply \eqref{eq:A} by $q_n^{Ls}$ and set $s=(LX_n)^{-1}$.
Each component counted in \eqref{eq:long} contributes at least one,
and $q_n^{(L-1)s}\le e^n$. The last assertion follows from
$\log(CLX_n^2)/(X_n-1)\to0$.
\end{proof}

\begin{rem}\label{rem:tail}
The two weighted estimates also describe the distribution of the
component lengths. List these lengths in decreasing order
$b_{n,1}\ge b_{n,2}\ge\cdots$, appending zeros. For $t\ge1$,
\begin{equation}\label{eq:tail}
 \sum_{j>(CX_nt)^n} b_{n,j}\le \frac{C^n}{q_n}\,2^{-nt/2},
 \qquad X_n=1+\frac{\log q_n}{n}.
\end{equation}
Indeed, take $z=e^{-1/t}$ in \eqref{eq:weightN}. Each component with
$m(B)\le nt$ contributes at least $e^{-n}$, so there are at most
$(CX_nt)^n$ such components, since $1-z\ge(1-e^{-1})/t$.
By \eqref{eq:weightL} all other components have total length at most
$C^n q_n^{-1}2^{-nt/2}$. Removing the same number of longest
components can only decrease the remaining length.
\end{rem}

\section{Exclusion of auxiliary intervals and total length}\label{sec:length}

For $H=B_M(x)+u\Pi_M\in\mathcal A_n$, let $\{v_a\}$ be an orthonormal
eigenbasis with eigenvalues $\lambda_a$. For a finite union $G$ of
intervals, allowing arbitrary choices of endpoints, put
\[
 P_H(G)^2:=\sum_{\lambda_a\in G}\|\Gamma_Mv_a\|^2
 =\tr(\Pi_M\one_G(H))\le2.
\]
We first bound the length swept out by the ordered eigenvalues in $G$.
We then estimate the endpoint mass of their joint spectral subspace.

\subsection{Variation of the eigenvalues}
\begin{lem}\label{lem:variation}
Let $n\ge4$ and let $G\subseteq\R$ be a finite union of intervals.
Then
\begin{equation}\label{eq:variation}
 |\mathcal T_n\cap G|
 \le \frac C{q_n}\sup_{H\in\mathcal A_n}P_H(G),
\end{equation}
where $C$ is independent of $\alpha$, $n$ and the number of
components of $G$.
\end{lem}
\begin{proof}
Fix $M\in\mathcal M_n$ and write $P=\Pi_M$ and $H=H(x,u)=B_M(x)+uP$.
Since $n\ge4$, both possible lengths are at least three. Thus $P$
is the orthogonal projection onto the two endpoint coordinates.

\step{The derivative bound}
We use the following decomposition of the phase derivative, proved
in Appendix~\ref{sec:commutator} by the commutator method of
Becker, Jitomirskaya and Krasovsky \cite[Lemmas~7.6--7.7]{BJK}.
For $H\in\mathcal A_n$ there are matrices $L$ and $Z$ such that
\begin{equation}\label{eq:residual}
 \partial_x H=[L,H]+Z+Z^*,\qquad Z=ZP,\qquad \|Z\|_{\HS}\le C .
\end{equation}
The same identity holds for $\partial_u H=P$ with $L=0$ and $Z=P/2$.

At a simple eigenvalue, differentiating $Hv_a=\lambda_a v_a$ gives
$\partial_\xi\lambda_a=\langle v_a,(\partial_\xi H)v_a\rangle$
for $\xi=x,u$. Since $H$ is self-adjoint,
\[
 \langle v_a,[L,H]v_a\rangle
 =\lambda_a\langle v_a,Lv_a\rangle-\langle Hv_a,Lv_a\rangle=0 .
\]
By $Z=ZP$ we therefore have
\[
 |\partial_\xi\lambda_a|
 =2|\Re\langle Z^*v_a,Pv_a\rangle|
 \le2\|Z^*v_a\|\|Pv_a\|.
\]
At every point of simple spectrum, Cauchy--Schwarz now gives
\begin{equation}\label{eq:varbound}
 \begin{aligned}
 \sum_{\lambda_a\in G}|\partial_\xi\lambda_a|
 &\le 2\left(\sum_{\lambda_a\in G}\|Z^*v_a\|^2\right)^{1/2}\left(\sum_{\lambda_a\in G}\|Pv_a\|^2\right)^{1/2}\\
 &\le 2\|Z\|_{\HS}P_H(G)\le C P_H(G).
 \end{aligned}
\end{equation}
In particular the bound is independent of the number of eigenvalues
in $G$.

\step{Variation along the boundary}
Let $\gamma:[0,T]\to\R^2$ traverse the two horizontal sides and
the right side of the parameter rectangle in \eqref{eq:family} at
unit speed, so $T=(4+2\Gamma_0)/q_n$. Since $P\ge0$, each ordered
eigenvalue is nondecreasing in $u$ by the min--max principle.
Its minimum and maximum therefore lie on the two horizontal sides.
By continuity, $\mu_a:=\lambda_a\circ\gamma$ attains the full range
$I_a$ of $\lambda_a$ on the rectangle, so $\mu_a([0,T])=I_a$.

The functions $\mu_a$ are Lipschitz by the min--max principle.
For each component $J$ of $\mu_a^{-1}(G^\circ)$, the fundamental
theorem of calculus bounds the length of $\mu_a(J)$ by the variation
of $\mu_a$ on $J$. Since $\partial G$ is finite, we obtain
\[
 |I_a\cap G| \le \sum_J|\mu_a(J)|
 \le \sum_J\int_J|\mu_a'(t)|\,\dd t
 =\int_{\mu_a^{-1}(G^\circ)}|\mu_a'(t)|\,\dd t .
\]
The Jacobi recurrence gives simple spectrum whenever all internal
bonds are nonzero. They vanish at only finitely many points on the
horizontal sides and nowhere on the right side by irrationality.
Thus \eqref{eq:varbound} applies almost everywhere along $\gamma$.
Summing over $a$ gives
\[
 \left|G\cap\bigcup_a I_a\right|
 \le\int_0^T\sum_{\mu_a(t)\in G^\circ}|\mu_a'(t)|\,\dd t
 \le CT\sup_{H\in\mathcal A_n}P_H(G).
\]
Summing over $M\in\mathcal M_n$ proves \eqref{eq:variation}.
\end{proof}

\subsection{Decay from the two endpoints}
\begin{proof}[Proof of Proposition~\ref{prop:length}]
Put $G=V_{\mathbf{L}}$ and $N=|\mathbf{L}|_1$. Fix
$H=B_M(x)+u\Pi_M\in\mathcal A_n$. By Lemma~\ref{lem:variation} it
suffices to show $P_H(G)\le\sqrt2\,2^{-N}$. We prove this by following
each eigenvector from the two endpoints towards the interior.

Take $Hv=Ev$ with $E\in G$. To include the endpoint terms in the
recurrence, put $v_{-1}=v_0$, $v_M=v_{M-1}$ and $c_0=c_M=u$.
With $c_j=b_j(x)$ for $0<j<M$, the equation at every site reads
$c_jv_{j-1}+c_{j+1}v_{j+1}=Ev_j$.

Fix $i$ with $L_i>0$. Since $E\notin\mathcal C_i(L_i)$,
we have $L_i\le b_i^*$. Use \eqref{eq:scale} and put $r=4L_i/Q$ as in
\eqref{eq:parent}. Consider a block $[s,t)\subseteq[0,M)$ with
$t-s=q$ and $\|x+k\alpha\|_{\T}\le r$ at both cuts $k=s,t$.
For $B=B_q(x+s\alpha)$, exclusion from $\mathcal C_i(L_i)$ gives
invertibility of $B+\xi\Pi_q-E$ for $|\xi|\le\Gamma r$, since
integer phase shifts preserve the spectrum.
Thus the self-adjoint matrix $R=\Gamma_q(B-E)^{-1}\Gamma_q^*$
satisfies
\begin{equation}\label{eq:compressed}
 \|R\|<(\Gamma r)^{-1}.
\end{equation}
Indeed, Sylvester's determinant identity gives
\[
 \det(I_2+\xi R)=\frac{\det(B+\xi\Pi_q-E)}{\det(B-E)}\ne0
 \qquad (|\xi|\le\Gamma r).
\]
Each nonzero eigenvalue $\mu$ of $R$ gives a root $\xi=-1/\mu$,
which must therefore satisfy $|\xi|>\Gamma r$. So \eqref{eq:compressed} holds.

Restricting the eigenvalue equation
$Hv=Ev$ to $[s,t)$ gives
\[
 (B-E)v_{[s,t)}=-\Gamma_q^*
 \begin{pmatrix}
 c_s v_{s-1}\\
 c_t v_t
 \end{pmatrix}.
\]
Since $B-E$ is invertible, applying
$\Gamma_q(B-E)^{-1}$ to both sides yields
\[
 \begin{pmatrix}
 v_s\\
 v_{t-1}
 \end{pmatrix}
 =-R\begin{pmatrix}
 c_s v_{s-1}\\
 c_t v_t
 \end{pmatrix}.
\]
This also holds for $q=1$, when $\Gamma_1$ repeats the same entry.
For $k\in\{s,t\}$ with $0<k<M$, the phase bound gives
\[
 |c_k|\le 2\pi\|x+k\alpha\|_{\T}
 \le 2\pi r\le\Gamma_0r.
\]
At either endpoint of the original matrix, we have
\[
 |c_k|=|u|\le\frac{\Gamma_0}{q_n}
 \le\frac{\Gamma_0}{Q}\le\Gamma_0r,
\]
since $Q=q_{i+1}\le q_n$ and $L_i\ge1$. Since $\Gamma=4\Gamma_0$,
\eqref{eq:compressed} yields
\[
 4\max\{|v_s|,|v_{t-1}|\}\le |v_{s-1}|+|v_t|.
\]
If $|v_{s-1}|\le |v_s|$, the first term on the right can be
absorbed on the left, leaving $3\max\{|v_s|,|v_{t-1}|\}\le |v_t|$.
In particular,
\begin{equation}\label{eq:move}
 |v_{s-1}|\le |v_s|
 \quad\Longrightarrow\quad
 2|v_s|\le |v_t|\quad\text{and}\quad |v_{t-1}|\le |v_t|.
\end{equation}
The second inequality is precisely the hypothesis at the next
block, whatever its length. The same argument works from right to left.

Consider $M=q_m$ with $m=n$ or $n-1$. If $m=n-1$, then $L_{n-1}=0$
because
$E\in\sigma(H)\subseteq\mathcal C_{n-1}(1)$ by \eqref{eq:family}
and \eqref{eq:parent}.
Starting at either endpoint, take $L_i$ blocks of length $q_i$
in decreasing order of $i<m$, skipping zero entries. Since $L_i\le b_i^*=\lfloor a_{i+1}/16\rfloor$,
the total length of these blocks satisfies
\begin{equation}\label{eq:travel}
 S:=\sum_{i<m}L_iq_i
 \le\frac1{16}\sum_{i<m}(q_{i+1}-q_{i-1})
 =\frac{q_m+q_{m-1}-1}{16}<M .
\end{equation}

We verify the phase bound at both ends of every block. Write
$\theta(k)=\|x+k\alpha\|_{\T}$. Since $M=q_m$ and $m+1\ge n$,
\eqref{eq:delta} gives
\[
 \max\{\theta(0),\theta(M)\}
 \le |x|+\|q_m\alpha\|_{\T}
 \le \frac1{q_n}+\frac1{q_{m+1}}\le\frac2{q_n}.
\]
Suppose that level $i$ starts at a cut $k$ with
$\theta(k)\le 2/q_{i+1}$. This holds at the first level used since
$q_{i+1}\le q_n$. The successive cuts are $k_\ell=k\pm\ell q_i$,
with $+$ when moving to the right and $-$ when moving to the left.
Since $q_i\alpha=p_i+\delta_i$,
for $0\le\ell\le L_i$ we have
\[
 \begin{aligned}
 \theta(k_\ell)
 &=\|x+k\alpha\pm\ell\delta_i\|_{\T}\le\theta(k)+\ell|\delta_i|
 \le\frac{2+L_i}{q_{i+1}}
 \le\frac{4L_i}{q_{i+1}}=r ,
 \end{aligned}
\]
where the last inequality uses $L_i\ge1$. To pass to any subsequent
level $j<i$, use $16L_i\le a_{i+1}$ and $q_{i+1}\ge a_{i+1}q_i$
to obtain
\[
 \theta(k_{L_i})\le\frac{4L_i}{q_{i+1}}
 \le\frac{a_{i+1}}{4q_{i+1}}
 \le\frac1{4q_i}\le\frac2{q_{j+1}} .
\]
This completes the induction over the levels with $L_i>0$.

Starting with $v_{-1}=v_0$ on the left and $v_M=v_{M-1}$ on the
right, we apply \eqref{eq:move} in the two inward directions.
After $N$ blocks we have
\[
 |v_0|\le 2^{-N}|v_S|,\qquad
 |v_{M-1}|\le 2^{-N}|v_{M-1-S}|.
\]
Since $S$ is independent of the eigenvector, Bessel's inequality gives
\begin{equation}\label{eq:mass}
 \begin{aligned}
 P_H(G)^2
 &=\sum_{\lambda_a\in G}\big(|v_a(0)|^2+|v_a(M-1)|^2\big)\\
 &\le 4^{-N}\sum_{\lambda_a\in G}
 \big(|v_a(S)|^2+|v_a(M-1-S)|^2\big)\le 2\cdot4^{-N}.
 \end{aligned}
\end{equation}
Since $G\subseteq\mathcal T_n$, Lemma~\ref{lem:variation} now gives
$|G|\le Cq_n^{-1}2^{-N}$.
\end{proof}

\section{Counting components by local spectral mass}\label{sec:count}

To prove Proposition~\ref{prop:number} we first count eigenvalues in
$F_{\mathbf{L}}$. We keep the finite matrix and the energy set fixed
throughout the count. Only the interval of sites is subdivided.

\subsection{The trace and the two polynomial estimates}
Let $H=B_M(x)$, let $F\subseteq\R$ be Borel, and let $N(H,F)$
count eigenvalues in $F$ with multiplicity. Put
\[
 P=\one_F(H),\qquad V=\Ran P,\qquad
 \rho_P(I)=\|\one_I P\|^2\quad(I\subseteq[0,M)).
\]
Here $\one_I$ is the coordinate projection. Thus $\rho_P(I)$ is
the smallest nonnegative constant such that
\begin{equation}\label{eq:localmass}
 \|v_I\|^2\le \rho_P(I)\|v\|^2\qquad(v\in V).
\end{equation}
It is increasing under inclusion. On a single site $a$ we have
$\rho_P(\{a\})=\|Pe_a\|^2=\langle Pe_a,e_a\rangle$, so
\begin{equation}\label{eq:trace}
 N(H,F)=\tr P=\sum_{a=0}^{M-1}\rho_P(\{a\}).
\end{equation}
We shall estimate this sum by successive subdivisions at the
denominators of $\alpha$.

At level $i$ recall \eqref{eq:scale} and put
\begin{equation}\label{eq:lambda}
 \vartheta=2^{-1/4},\qquad
 \Lambda_i=1+\sum_{\ell=0}^i\vartheta^{i-\ell}\log(1+a_{\ell+1}).
\end{equation}
The last digit accounts for a harmonic sum over the blocks. The
earlier digits enter the sine product estimates in
Section~\ref{sec:poly}. For the count we shall use
\begin{equation}\label{eq:arith}
 \Lambda_i\ge1+\log(1+a_{i+1}),\qquad
 \sum_{i<n}\Lambda_i
 \le n+\frac{n\log 2+\log q_n}{1-\vartheta}.
\end{equation}
Indeed, reversing the order of summation gives a geometric series for
each digit, and $\prod_{j=1}^n(1+a_j)\le2^n q_n$.

For $m\ge1$ write $\poly_m(E)=\det(EI-B_m(0))$. Two properties of
the same polynomial enter the proof. The first bounds its size on
the prescribed energy set. The second compares a vector on two
consecutive intervals of $2q$ sites, which we call windows. We index
both restrictions from zero.

\begin{prop}\label{prop:polybounds}
There is an absolute constant $C_0$ such that the following holds
for every integer $d\ge1$ satisfying
\begin{equation}\label{eq:good}
 A\ge C_0d\Lambda_i .
\end{equation}
On the auxiliary intervals one has
\begin{equation}\label{eq:smallpoly}
 \sup_{E\in\mathcal C_i(d)}|\poly_q(E)|\le Cdh .
\end{equation}
Moreover, for $y\in\R$, $\tau=h+\|qy\|_{\T}$ and $\chi=(-1)^{pq}$,
every vector $v$ on $[0,4q)$ satisfies
\begin{equation}\label{eq:shift}
 \|v_{[2q,4q)}+\chi v_{[0,2q)}\|
 \le Ch(\Lambda_i+\tau^{-1})\|v\|
       +\frac C\tau\|(\poly_q(J_y)v)_{[q,3q)}\|.
\end{equation}
\end{prop}

Both estimates are proved in Section~\ref{sec:poly}. Since $J_y$
is tridiagonal and $\poly_q$ has degree $q$, the middle $2q$ rows
in \eqref{eq:shift} use only sites in $[0,4q)$. The estimate thus
applies to any two successive windows of $H$ with their actual
starting phase, including windows at the ends of the matrix.

\subsection{One subdivision}
\begin{lem}\label{lem:massstep}
Let $d\ge1$ be an integer and suppose $F\subseteq\mathcal C_i(d)$.
Partition an interval $I$ of $Q=q_{i+1}$ sites into $A=a_{i+1}$
consecutive blocks $I_1,\ldots,I_A$ of length $q=q_i$ and a final
block $I_*$ of length $q_{i-1}$, omitted if empty. Then
\begin{equation}\label{eq:massstep}
 \sum_{k=1}^A\rho_P(I_k)+\rho_P(I_*)
       \le C d\Lambda_i\,\rho_P(I).
\end{equation}
The constant is independent of $M$, $x$, $F$ and the position of $I$.
\end{lem}
\begin{proof}
The case $V=\{0\}$ is immediate. If $A<C_0d\Lambda_i$,
monotonicity bounds the left side by $(A+1)\rho_P(I)$, as required.
Assume \eqref{eq:good} and put $m=\lfloor A/2\rfloor$. Pair the
blocks into $m$ windows $W_j=I_{2j+1}\cup I_{2j+2}$, $0\le j<m$.
If $I$ begins at $a$, set
\[
 y_j=x+(a+2jq)\alpha,\qquad \tau_j=h+\|q y_j\|_{\T}.
\]
Our first aim is to show that for every $0\le j<m$,
\begin{equation}\label{eq:singlewindow}
 \rho_P(W_j)\le Ch\left(\Lambda_i+\frac d{\tau_j}\right)\rho_P(I).
\end{equation}

\step{A weighted variation estimate}
Fix a unit vector $v\in V$ and put $w=\poly_q(H)v$. The spectral
theorem and \eqref{eq:smallpoly} give $\|w\|\le Cdh$.
Since $P$ commutes with $\poly_q(H)$, we also have $w\in V$.
Applying \eqref{eq:localmass} to both vectors yields
\begin{equation}\label{eq:localpair}
 \|v_I\|\le\sqrt{\rho_P(I)},\qquad
 \|w_I\|\le Cdh\sqrt{\rho_P(I)} .
\end{equation}
Write $r_j=\|v_{W_j}\|$. For $0\le j<m-1$ let $K_j=W_j\cup W_{j+1}$
and let $U_j$ consist of the middle $2q$ sites of $K_j$.
By the reverse triangle inequality and \eqref{eq:shift},
\[
 |r_{j+1}-r_j|
 \le Ch(\Lambda_i+\tau_j^{-1})\|v_{K_j}\|
      +C\tau_j^{-1}\|w_{U_j}\|.
\]
The bound for $\|w_I\|$ in \eqref{eq:localpair} carries a factor
$d$. We therefore choose the weight
\[
 \beta_j=\frac{1}{\Lambda_i+d/\tau_j}
         =\frac{\tau_j}{d+\Lambda_i\tau_j}.
\]
This gives $\beta_j(\Lambda_i+\tau_j^{-1})\le1$ and
$\beta_j/\tau_j\le1/d$. Moreover $0<\beta_j\le1$ and
$|\beta_{j+1}-\beta_j|\le2h$. Indeed,
$|\tau_{j+1}-\tau_j|\le2q|\delta|=2h$ and the derivative of
$t/(d+\Lambda_i t)$ on $t\ge0$ is at most $1/d\le1$.

Multiplying by $\beta_j(r_j+r_{j+1})$ and using
$r_j+r_{j+1}\le\sqrt2\|v_{K_j}\|$ gives
\[
 \begin{aligned}
 |\beta_{j+1}r_{j+1}^2-\beta_j r_j^2|
 &\le 2h r_{j+1}^2+\beta_j|r_{j+1}^2-r_j^2|\\
 &\le Ch\|v_{K_j}\|^2+\frac C d\|v_{K_j}\|\|w_{U_j}\|.
 \end{aligned}
\]
The $K_j$ overlap at most twice and the $U_j$ are disjoint.
By Cauchy--Schwarz and \eqref{eq:localpair},
\begin{equation}\label{eq:windowvar}
 \sum_{j=0}^{m-2}|\beta_{j+1}r_{j+1}^2-\beta_j r_j^2|
 \le Ch\|v_I\|^2+\frac C d\|v_I\|\|w_I\|
 \le Ch\rho_P(I).
\end{equation}
Each $\beta_j r_j^2$ is bounded by the average of this sequence
plus its total variation.
Since the windows are disjoint and $1/m\le Ch$ by \eqref{eq:delta},
\eqref{eq:windowvar} gives
\[
 \beta_j r_j^2\le \frac1m\sum_{k=0}^{m-1}\beta_k r_k^2+Ch\rho_P(I)
 \le (m^{-1}+Ch)\rho_P(I)\le Ch\rho_P(I).
\]
Now take the supremum over all unit vectors in $V$ for this fixed
$j$ and divide by $\beta_j$ to obtain \eqref{eq:singlewindow}.

\step{Summing the window bounds}
Modulo one, the numbers $qy_j$ have representatives
$qy_0+2jq\delta$ of spacing $2h$ and total span less than $Ah<1$.
For each integer $k\ge0$ only a bounded number of them satisfy
$kh\le\|qy_j\|_{\T}<(k+1)h$. Indeed, the corresponding set in an
interval of length one is a union of at most four intervals of
length at most $h$. Hence
\[
 \sum_{j=0}^{m-1}\frac h{\tau_j}
 \le C\sum_{0\le k\le 1/(2h)}\frac1{k+1}
 \le C\log(2+A).
\]
Since $mh\le1$, summing \eqref{eq:singlewindow} gives
\[
 \sum_{j=0}^{m-1}\rho_P(W_j)
 \le C\big(\Lambda_i+d\log(2+A)\big)\rho_P(I)
 \le Cd\Lambda_i\rho_P(I)
\]
by \eqref{eq:arith}. Each of the two blocks in $W_j$ contributes
at most $\rho_P(W_j)$. The possible unpaired block and $I_*$
contribute at most $2\rho_P(I)$ together. This proves
\eqref{eq:massstep}.
\end{proof}

\subsection{Iteration down to single sites}
For positive integers $d_0,\ldots,d_{n-1}$ set
\begin{equation}\label{eq:prefixes}
 F^{(k)}=\mathcal S_0\cap\bigcap_{i<k}\mathcal C_i(d_i),\qquad
 Z_k=\prod_{i<k}(C_2 d_i\Lambda_i),\qquad 0\le k\le n,
\end{equation}
where $C_2\ge3$ is at least the constant in Lemma~\ref{lem:massstep}.
In particular $F^{(0)}=\mathcal S_0$ and $Z_0=1$.

\begin{prop}\label{prop:tracecount}
For $0\le k\le n$, $M\in\mathcal M_k$ and every $x\in\R$,
\begin{equation}\label{eq:tracecount}
 N(B_M(x),F^{(k)})\le Z_k .
\end{equation}
\end{prop}
\begin{proof}
Fix $k,M,x$ and take $P=\one_{F^{(k)}}(B_M(x))$. For every $j\le k$
and every interval $I\subseteq[0,M)$ of length $q_j$ we claim
\[
 \sum_{a\in I}\rho_P(\{a\})\le Z_j\rho_P(I).
\]
For $j=0$ this is equality. At the step from $j$ to $j+1$,
subdivide $I$ of length $q_{j+1}$ as in Lemma~\ref{lem:massstep}.
The induction bound on each subinterval uses at most $Z_j$, since
$Z_{j-1}\le Z_j$ when a shorter block is present. For $j<k$ we have
$F^{(k)}\subseteq\mathcal C_j(d_j)$, so \eqref{eq:massstep} yields
\[
 \sum_{a\in I}\rho_P(\{a\})
 \le Z_j\left(\sum_{\ell=1}^{a_{j+1}}\rho_P(I_\ell)+\rho_P(I_*)\right)
 \le Z_{j+1}\rho_P(I).
\]
This proves the claim with the same $P$ at every step. Apply it
to $[0,M)$ and use \eqref{eq:trace} and $\rho_P([0,M))\le1$.
\end{proof}

\subsection{From eigenvalues to components}
For a finite union $F$ of bounded intervals let $c(F)$ count its
connected components, including isolated points. We allow either
choice at each endpoint. If $U$ is a finite union of closed
intervals $J_k$, each marked at some $e_k\in J_k$, then
\begin{equation}\label{eq:mark}
 c(F\cap U)\le 2c(F)+\#\{k:e_k\in F\}.
\end{equation}
Indeed, fix a component $J$ of $F$. Intervals marked in $J$
contribute at most one component each. Those that meet $J$ and are
marked to its left have nested intersections with $J$, and so
contribute at most one further component. The same holds on the
right. Summing over $J$ proves \eqref{eq:mark}.

\begin{proof}[Proof of Proposition~\ref{prop:number}]
Take $d_i=L_i+1$ in \eqref{eq:prefixes}, so $F^{(n)}=F_{\mathbf{L}}$.
Mark the intervals in $\mathcal C_i(d_i)$ by the corresponding
eigenvalues of $B_{q_i}(0)$. By \eqref{eq:mark} and
\eqref{eq:tracecount},
\[
 c(F^{(i+1)})\le 2c(F^{(i)})+N(B_{q_i}(0),F^{(i)})
                 \le 2c(F^{(i)})+Z_i .
\]
This remains true when $\mathcal C_i(d_i)=\R$, since then
$F^{(i+1)}=F^{(i)}$. As $c(F^{(0)})=1$ and $Z_{i+1}\ge3Z_i$,
induction gives $c(F_{\mathbf{L}})\le Z_n$.

\step{The last two levels}
Write $F=F_{\mathbf{L}}$ and use \eqref{eq:scale} at $i=n$.
Marking the intervals in $\sigma_n$ in the same way gives
\[
 c(F\cap\sigma_n)\le2c(F)+N(B_q(0),F)\le3Z_n .
\]
Only $W=F\setminus\sigma_n$ remains, and
$c(W)\le c(F)+c(F\cap\sigma_n)\le4Z_n$. By \eqref{eq:mark},
\[
 c(W\cap\sigma_{n+1})\le 2c(W)+N(B_Q(0),W).
\]
To avoid a factor $A=a_{n+1}$, cut $B_Q(0)$ just once, after the
first $Aq$ sites. The first block has spectrum in $\sigma_n$.
Indeed, its successive $q$-blocks have phases $j\delta$ modulo one,
$0\le j<A$, with $A|\delta|<1/q$, and their connecting bonds have
modulus at most $2\pi/q$. The form comparison \eqref{eq:bracket}
and the intermediate value argument following it give the inclusion.

The second block has length $q_{n-1}$ and starting phase $A\delta$
modulo one. Cutting one bond changes the matrix by rank at most
two. By the min--max principle each half-line count changes by at
most two, so the count on each component of $W$ changes by at most
four. Since the first block contributes nothing on $W$,
\[
 N(B_Q(0),W)\le N(B_{q_{n-1}}(A\delta),F)+4c(W)\le Z_n+4c(W).
\]
Each component of $\mathcal S_n$ meeting $F$ contains a component
of $F\cap\mathcal S_n$. It follows that
\[
 \#\{B\in\mathcal B_n:B\cap F\ne\varnothing\}
 \le c(F\cap\sigma_n)+c(W\cap\sigma_{n+1})\le C Z_n .
\]
Finally \eqref{eq:arith} and the arithmetic--geometric mean
inequality give
\[
 \prod_{i<n}\Lambda_i\le
 \left(\frac1n\sum_{i<n}\Lambda_i\right)^n
 \le \left[C\left(1+\frac{\log q_n}{n}\right)\right]^n .
\]
Substitution in \eqref{eq:prefixes} proves \eqref{eq:number}.
\end{proof}

\section{Proof of the polynomial estimates}\label{sec:poly}

We prove Proposition~\ref{prop:polybounds}. Throughout this section
we use \eqref{eq:scale} and assume \eqref{eq:good}. Write
$\LL=q\Lambda_i$ and $r=4d/Q$. Taking $C_0$ sufficiently large
ensures $d\le b_i^*$, $h\Lambda_i\le 1/C_0$ and $\LL r\le4/C_0$.
Recall that $\poly_m(E)=\det(EI-B_m(0))$ and put
\[
 \poly_0=1,\qquad s_j=b_j(0),\qquad
 D_0=1,\qquad D_m=\prod_{j=1}^m s_j .
\]
In terms of the canonical solution in \eqref{eq:uv}, the determinant
formula in the proof of Lemma~\ref{lem:canonical} reads
$\poly_m(E)=D_m u_m(E)$. We now apply these polynomials to the
Jacobi family $J_x$. The expansion below separates the translations
by $\pm q$ from all shorter translations. After estimating the coefficients of
the shorter translations, we use the two extreme terms to compare
consecutive windows. The proof on $\mathcal C_i(d)$ requires one additional
estimate across a weak bond.

\subsection{The polynomial identity}
Expansion along the last row gives $\poly_1(E)=E$ and
\begin{equation}\label{eq:monic}
 \poly_{m+1}(E)=E\poly_m(E)-s_m^2\poly_{m-1}(E) \quad (m\ge1).
\end{equation}
For $0\le k\le m$ and $l\in\Z$ put
\[
 C_{m,k}=\frac{D_m}{D_kD_{m-k}},\qquad
 G_{m,l}(x)=\prod_{a=1}^m b_{l+a}(x).
\]
Since $\poly_m(J_x)$ is real symmetric, the following row expansion
is equivalent to the original column formula.

\begin{lem}[{Li and You \cite[Lemma~6.2, (6.12)]{LY}}]\label{lem:poly}
For every $m\ge0$, $j\in\Z$ and $x\in\R$,
\begin{equation}\label{eq:poly}
 (\poly_m(J_x)v)_j
 =\sum_{k=0}^m C_{m,k} G_{m,j-k}(x)v_{j+m-2k}.
\end{equation}
\end{lem}

The derivation of \eqref{eq:poly} uses only \eqref{eq:monic} and
trigonometric identities, so the arithmetic hypothesis in
\cite[(6.2)]{LY} is not needed here.

We record two local consequences. Since $J_x$ is tridiagonal, every
path of length at most $m$ starting at $j$ stays in $[j-m,j+m]$.
Thus, if $B_\Omega$ is the compression of $J_x$ to a finite interval
$\Omega$, formula \eqref{eq:poly} holds for $\poly_m(B_\Omega)$
whenever $[j-m,j+m]\subseteq\Omega$. Moreover, if $J_xv=Ev$ at
all sites $i$ with $|i-j|<m$, then $(J_x^a v)_j=E^a v_j$ for
$0\le a\le m$ by successive substitution. Hence the left-hand side
of \eqref{eq:poly} equals $\poly_m(E)v_j$ for such a local solution.

\subsection{The coefficients of the shorter translations}
The sum $\sum_{k=1}^{q-1}|2\sin(\pi kp/q)|^{-1}$ has order
$q\log q$ for $q\ge2$. Taking absolute values would therefore
introduce a factor $\log q$ even for bounded partial quotients.
To retain cancellation, put
\[
 t(k)=
 \begin{cases}
 q^{-1}\cot(\pi kp/q),&q\nmid k,\\
 0,&q\mid k,
 \end{cases}
 \qquad F_m=\sum_{k=1}^m t(k),\quad F_0=0.
\]
For a sequence $a$ and an integer interval $I$ define
$\osc_I a=\sup_{j,k\in I}|a_j-a_k|$. We use the condition
\begin{equation}\label{eq:osc}
 \|a\|_\infty\le C,\qquad
 \sum_{\nu=1}^R\osc_{I_\nu}a\le C\sqrt R
\end{equation}
for every family of $R$ pairwise disjoint integer intervals in the
domain. Translation, reflection and restriction preserve this bound.
Extension by zero outside an interval also preserves it up to an
absolute factor, as at most two of the disjoint intervals can cross
its endpoints.

\begin{lem}\label{lem:cot}
The sequence $F_m/\Lambda_i$ satisfies \eqref{eq:osc} on $0\le m<2q$.
If $a,b$ satisfy \eqref{eq:osc}, then on any two row and column
intervals of at most $q$ consecutive integers each,
\begin{equation}\label{eq:mat}
 \left\|\big(t(u-v)a_{u-v}b_{u+v}\big)_{u,v}\right\|
 \le C\Lambda_i .
\end{equation}
The constant in the second assertion depends only on the bounds
in \eqref{eq:osc}.
\end{lem}

For $q=1$ both assertions are immediate since $t$ vanishes.
For $q\ge2$ the proof is given in Appendix~\ref{sec:cot}. Since
$\sum_{k=1}^q t(k)=0$, we extend $F_m$ periodically to $\Z$.
The first assertion then holds on any fixed number of periods,
with a corresponding constant.
We use freely that products of a bounded number of sequences
satisfying \eqref{eq:osc} also satisfy it. This follows by estimating
the oscillation of a product one factor at a time.

We compare the sine products in \eqref{eq:poly} with the corresponding
products at $p/q$. At phase zero we omit the vanishing factors of
the rational product and restore them separately. This convention
lets us use the same estimate at a weak bond and in the interior
of a long block.

Take either $x=0$ or $\Delta=\|qx\|_{\T}>0$, and set
\[
 \kappa_x=\begin{cases}1& x=0,\\ \Delta^{-1}&\Delta>0.\end{cases}
\]
In primed sums and products omit the multiples of $q$ if $x=0$.
For $-q\le m\le4q$ define $R_m=R_m(x,z)$ by $R_0=1$ and
\begin{equation}\label{eq:ratio}
 \frac{R_b}{R_a}
  =\prod_{a<j\le b}'\frac{b_j(x+z)}{2\sin\pi(x+jp/q)}
       \qquad(-q\le a<b\le4q).
\end{equation}
Thus $R_m$ for $m<0$ is the reciprocal of the product from $m+1$
to zero. All retained factors are nonzero under the hypothesis below.
Write $c_k=1/s_k$ for $1\le k<q$ and $c_k=0$ otherwise.

\begin{lem}\label{lem:weights}
If $\eta=q(|z|+|\delta|)(\Lambda_i+\kappa_x)\le c_0$ for a sufficiently
small absolute $c_0$, the sequences $R_m^{\pm1}$ satisfy \eqref{eq:osc}
and $\max_m|R_m-1|\le C\eta$.
Moreover, under \eqref{eq:good}, for weights $a,b$ satisfying
\eqref{eq:osc} and row and column intervals of length $O(q)$,
\begin{equation}\label{eq:irrational}
 \left\|\big(c_{u-v}a_{u-v}b_{u+v}\big)_{u,v}\right\|\le C\LL .
\end{equation}
\end{lem}
\begin{proof}
Put $e_j=\|x+jp/q\|_{\T}$ and let $T_m$ be the partial sums of
$q^{-1}\cot\pi(x+jp/q)$ with the same omissions and origin as in
\eqref{eq:ratio}. On the retained indices we have
\begin{equation}\label{eq:distances}
 e_j\ge(q\kappa_x)^{-1},\qquad
 \sum_{-q<j\le4q}'e_j^{-2}\le C q^2\kappa_x^2 .
\end{equation}
Also $T_m/(\Lambda_i+\kappa_x)$ satisfies \eqref{eq:osc}.
For $x=0$ these claims follow by permuting the nonzero residues and
applying Lemma~\ref{lem:cot}. Otherwise write $qx=a+\zeta$, with $a\in\Z$
and $|\zeta|=\Delta$. In each period the grid points are
$(l+\zeta)/q$ modulo one, $0\le l<q$, giving the first two bounds.
Choose $j_0p\equiv a\pmod q$. The difference between the summand of
$T_m$ and $t(j+j_0)$ is $O(\Delta^{-1})$ at $l=0$ and
$O(\Delta/\min(l,q-l)^2)$ elsewhere by the mean value theorem.
Its absolute sum is $O(\kappa_x)$, so the partial sums differ from
a translate of $F_m$ by a constant and an error of total variation
$O(\kappa_x)$. Since $T_0=0$, this proves the last assertion.

Set $u_j=z+j\delta/q$. Since $|u_j|\le e_j/2$, every ratio in
\eqref{eq:ratio} is positive. Taylor's formula gives on each interval
\[
 \log R_b-\log R_a
 =\pi\sum_{a<j\le b}'u_j\cot\pi(x+jp/q)
   +O\left(\sum_{a<j\le b}'u_j^2 e_j^{-2}\right).
\]
The affine sequence $u_j$ has supremum and total variation bounded
by $C(|z|+|\delta|)$. Summation by parts thus bounds the first term
by $Cq(|z|+|\delta|)\osc_{[a,b]}T$. The error sums to $O(\eta^2)$
over disjoint intervals by \eqref{eq:distances}. Hence the oscillations
of $\log R$ over $r$ disjoint intervals sum to at most $C\eta\sqrt r$.
Since $\log R_0=0$, exponentiation proves the first assertion.

For \eqref{eq:irrational} it suffices to consider intervals of length
at most $q$ by subdivision. At $x=0$, \eqref{eq:distances} gives
\[
 \sum_{k=1}^{q-1}\left|\frac{c_k}{q}
     -\frac{1}{2q\sin(\pi kp/q)}\right|
 \le\frac{C|\delta|}{q}\sum_{k=1}^{q-1}\|kp/q\|_{\T}^{-2}\le Ch .
\]
The Schur test bounds the resulting error in the normalized matrix
by $Ch$. For $1\le k<q$ we have
\[
 \frac{e^{\ii\pi kp/q}}{2q\sin(\pi kp/q)}
   =\tfrac12 t(k)+\frac{\ii}{2q}.
\]
With $k=u-v$ the exponential separates into row and column phases.
Insert the cutoff $1\le k<q$ in $a_k$. Lemma~\ref{lem:cot} controls
the first term and the second has bounded absolute row and column
sums. Multiplication by $q$ proves \eqref{eq:irrational}.
\end{proof}

We shall use the following two consequences. For $0\le m<q$ write
\[
 \aux_m(z)=\prod_{j=1}^m\frac{b_j(z)}{s_j}
           =\frac{R_m(0,z)}{R_m(0,0)}.
\]
For $\LL(|z|+|\delta|)$ sufficiently small, $\aux_m(z)^{\pm1}$
are uniformly bounded and satisfy \eqref{eq:osc}. Also, abbreviating
$G_{q,l}$ to $G_l$, we have
\begin{equation}\label{eq:coeff}
 C_{q,k}=(-1)^{(p+1)(k-1)}s_q c_k\aux_{k-1}(-\delta)
            \quad(1\le k<q),
\end{equation}
since $s_{q-j}=(-1)^{p+1}b_j(-\delta)$.

Suppose that $G_l(x)=B(-1)^{pl}w_l$ on an interval of indices,
where $w$ satisfies \eqref{eq:osc}. The terms in \eqref{eq:poly}
with $m=q$, $1\le k<q$ and $j-k$ in this interval define a matrix
of norm at most
\begin{equation}\label{eq:middle}
 C|B|h\Lambda_i
\end{equation}
on row and column intervals of length $O(q)$. Indeed, writing
$j=2u+e$, $j+q-2k=2v+q+e$, $e=0,1$, gives $k=u-v$ and
$j-k=u+v+e$. The signs separate into row and column signs.
Extend $w$ by zero and apply \eqref{eq:irrational} with
\eqref{eq:coeff} and $|s_q|\le2\pi|\delta|$. The two terms left
out of this estimate have $C_{q,0}=C_{q,q}=1$.

\subsection{Comparison of successive windows}
\begin{proof}[Proof of \eqref{eq:shift}]
Write $\Delta=\|qy\|_{\T}$, so $\tau=\Delta+h$. If $\Delta\le h$,
then $h/\tau\ge1/2$ and the bound follows from
$\|v_{[2q,4q)}+\chi v_{[0,2q)}\|\le\sqrt2\|v\|$. Otherwise
$\Delta<\tau<2\Delta$. The same trivial bound applies if
$\eta=h(\Lambda_i+\Delta^{-1})>c_0$, since
$h(\Lambda_i+\tau^{-1})\ge\eta/2$.

Suppose now $\eta\le c_0$ and let $B=\prod_{j=1}^q 2\sin\pi(y+jp/q)$.
The rational sine product gives $|B|=2|\sin\pi qy|\asymp\Delta$.
Shifting this product by one site multiplies it by $(-1)^p$.
Consequently for $0\le l\le3q$,
\[
 G_l(y)=(-1)^{pl}B\,w_l,\qquad
 w_l=R_{l+q}(y,0)/R_l(y,0).
\]
By Lemma~\ref{lem:weights}, $w$ satisfies \eqref{eq:osc} and
$\max_l|w_l-1|\le C\eta$. In rows $q\le j<3q$ of \eqref{eq:poly}
the shorter translations have norm at most $C|B|h\Lambda_i\|v\|$
by \eqref{eq:middle}, and are absent when $q=1$. Replacing
$w_j,w_{j-q}$ by one in the two remaining terms costs at most
$C|B|\eta\|v\|$ in norm. Their sum after replacement is
\[
 (-1)^{pj}B\big(v_{j+q}+\chi v_{j-q}\big).
\]
Taking the norm over these rows and dividing by $|B|\asymp\tau$
gives \eqref{eq:shift}.
\end{proof}

\subsection{A solution across a weak bond}
We need only the size of a solution on the far side of a cut.
Applying the same row identity from both sides of the bond allows
us to eliminate the common polynomial vector. For related connection
formulas see \cite[Lemma~8.1 and (8.9)]{QW}.

\begin{lem}\label{lem:phase}
Let $q\ge2$. Suppose $g$ satisfies $J_zg=Eg$ in the interior of
$[-q,q)$ and $b_0(z)g_{-1}=tg_0$. If $\LL(|z|+|\delta|+|t|)$ is
sufficiently small, then
\begin{equation}\label{eq:across}
 |b_0(z)|\,\|g_{[-q,0)}\|
 \le C\big(|t|+|b_0(z)|\big)\|g_{[0,q)}\|.
\end{equation}
\end{lem}
\begin{proof}
Put $b=b_0(z)$. For $0\le m<q$ define the vectors $g_+,g_-$ and $f$ by
\[
 (g_+)_m=g_m,\qquad (g_-)_m=(-1)^m g_{-1-m},\qquad
 f_m=\frac{\poly_m(E)}{D_m}.
\]
Let $D(z)$ be diagonal with entries $\aux_m(z)$ and put
\[
 e_+=D(z)g_+-g_0 f,\qquad e_-=D(-z)g_- -g_{-1}f.
\]
We claim that
\begin{equation}\label{eq:twofaces}
 \|e_\pm\|
 \le C\LL|b|\big(\|g_+\|+\|g_-\|\big).
\end{equation}
Indeed, apply \eqref{eq:poly} at site zero and divide by $D_m$.
For $k\ge1$ the product from $1-k$ to $m-k$ contains the bond $b$.
Separating the factors on either side gives
\[
 g_0 f_m=\aux_m(z)g_m+
 b\sum_{k=1}^m(-1)^{k-1}c_k
       \aux_{k-1}(-z)\aux_{m-k}(z)g_{m-2k}.
\]
For $m=2u+e$ and $m-2k=2v+e$ we have $k=u-v$ and $m-k=u+v+e$.
Extend the weights by zero, so that $m-k\ge0$ is enforced by the
second weight. The sign $(-1)^{k-1}$ separates into row and column
signs. Estimate \eqref{eq:irrational} on each parity proves the
bound for $e_+$. The reflected sequence $\check g_j=(-1)^jg_{-1-j}$
solves the equation at phase $-z$ since $b_{-j}(z)=-b_j(-z)$.
The same argument applied to $\check g$ gives the bound for $e_-$.

The boundary condition $bg_{-1}=tg_0$ eliminates $f$ and gives
\[
 bD(-z)g_- -tD(z)g_+=b e_- -t e_+ .
\]
Since $D(z)$ and $D(-z)^{-1}$ have bounded norm, \eqref{eq:twofaces}
gives
\[
 |b|\|g_-\|\le C|t|\|g_+\|
       +C\LL(|t|+|b|)|b|\big(\|g_+\|+\|g_-\|\big).
\]
As $|b|\le2\pi|z|$, the smallness assumption makes
$C\LL(|t|+|b|)\le1/2$. Moving the term in $|b|\|g_-\|$ to the
left proves \eqref{eq:across}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:smallpoly}]
For $q=1$ we have $\poly_1(E)=E$ and $|E|\le2\Gamma r$ on
$\mathcal C_i(d)$ since $\Pi_1=2$. This suffices as $r\le8dh$.
Let $q\ge2$ and let $g$ be a unit eigenvector of $B_q(y)+t\Pi_q$
at $E$, with $|y|\le r$ and $|t|\le\Gamma r$.
First assume $b_0(y)b_q(y)\ne0$. Extend $g$ to $[-q,2q)$ by
solving $J_yg=Eg$ at all interior sites. At the two cuts we have
\[
 b_0(y)g_{-1}=tg_0,\qquad b_q(y)g_q=tg_{q-1}.
\]
The other bonds needed for the extension are nonzero by
\eqref{eq:distances} and $\LL(r+2|\delta|)\le C/C_0$.
At the left cut apply Lemma~\ref{lem:phase} directly. At the right
cut apply it to $((-1)^{(p+1)j}g_{q-1-j})_j$ at phase $-y-\delta$,
using $b_{q-j}(y)=(-1)^{p+1}b_j(-y-\delta)$. Since
$\LL(r+2|\delta|+|t|)\le C/C_0$, this gives
\begin{equation}\label{eq:outer}
 |b_0(y)|\,\|g_{[-q,0)}\|+|b_q(y)|\,\|g_{[q,2q)}\|\le Cr .
\end{equation}

We now apply \eqref{eq:poly} with $m=q$ on the central block.
For $-q\le l<q$ the product $G_l(y)$ contains exactly one bond
whose index is a multiple of $q$. Its index is $\nu=0$ for $l<0$
and $\nu=q$ for $l\ge0$. On each of these two ranges,
\[
 G_l(y)=\epsilon_\nu(-1)^{pl}q\,b_\nu(y)
          \frac{R_{l+q}(0,y)}{R_l(0,y)},\qquad |\epsilon_\nu|=1 .
\]
Indeed the remaining rational factors have product of modulus
$\prod_{j=1}^{q-1}|2\sin(\pi jp/q)|=q$, and a shift by one site
within either range changes the signed product by the factor $(-1)^p$.
The ratio satisfies \eqref{eq:osc} by Lemma~\ref{lem:weights}.

In row $0\le j<q$, a column $j+q-2k<0$ forces $j-k<0$, while
$j+q-2k\ge q$ forces $j-k\ge0$. Thus \eqref{eq:middle}, together
with the two translations by $\pm q$, bounds the contributions
from the left and right blocks by $Cq$ times the respective terms
of \eqref{eq:outer}. The contribution from the central block is
at most $Cqr$, since $|b_0(y)|+|b_q(y)|\le Cr$ and $h\Lambda_i\le1$.
On this block $\poly_q(J_y)g=\poly_q(E)g$ by the local equation.
Taking norms gives $|\poly_q(E)|\le Cqr\le Cdh$ by \eqref{eq:delta}.
If a cut bond vanishes, approximate $y$ within $[-r,r]$ by phases
with nonzero cut bonds and use continuity of each ordered eigenvalue.
\end{proof}

\appendix
\section{The boundary commutator}\label{sec:commutator}
We prove \eqref{eq:residual} for $n\ge4$, $M\in\mathcal M_n$
and $H=B_M(x)+uP\in\mathcal A_n$, where $P=\Pi_M$.
The identity is exact in the interior. Compression to a finite
interval leaves two boundary terms, whose norms we estimate below.

\step{The commutator identity}
Write $B=B_M(x)$, $b_j=b_j(x)$ and $[L,H]=LH-HL$.
Let $L$ be the real skew-symmetric matrix with zero entries at
odd distances from the diagonal and
\[
 L_{j,j+2l}=c_l=\frac{(-1)^{l+1}\pi}{2\sin(\pi l\alpha)}
 \quad(l\ge1),\qquad c_0=0 .
\]
Extend $B$ and $L$ by the same formulas to the sites
$-1,0,\ldots,M-1,M$, obtaining $\widehat B$ and $\widehat L$.
Let $\mathcal I=\{0,\ldots,M-1\}$. For $j,k\in\mathcal I$ with
$k=j+2l+1$ and $l\ge0$, tridiagonality gives
\[
 \begin{aligned}
 {[\widehat L,\widehat B]}_{j,k}
 &=\widehat L_{j,k-1}b_k+\widehat L_{j,k+1}b_{k+1}
   -b_j\widehat L_{j-1,k}-b_{j+1}\widehat L_{j+1,k}\\
 &=c_l(b_{j+2l+1}-b_{j+1})+c_{l+1}(b_{j+2l+2}-b_j)\\
 &=4\cos\pi(x+(j+l+1)\alpha)\\
 &\qquad{}\times
 \big[c_l\sin(\pi l\alpha)+c_{l+1}\sin(\pi(l+1)\alpha)\big].
 \end{aligned}
\]
For $l\ge1$ the two terms in brackets cancel. For $l=0$ the
bracket equals $\pi/2$, giving $2\pi\cos\pi(x+(j+1)\alpha)
=\partial_x b_{j+1}$. Entries at even distances vanish by parity,
and the commutator is symmetric. Hence
$[\widehat L,\widehat B]_{\mathcal I,\mathcal I}=\partial_x B$.

We now account for the terms lost upon compression. Let $e_j$
denote the coordinate vectors in $\C^M$ and put
\[
 a_-=(\widehat L_{j,-1})_{j\in\mathcal I},\qquad
 a_+=(\widehat L_{j,M})_{j\in\mathcal I},\qquad
 Y=b_0a_-e_0^*+b_Ma_+e_{M-1}^* .
\]
In the product $\widehat L\widehat B$ the two exterior indices
$-1,M$ contribute exactly $Y$ to the compression. Since
$-\widehat B\widehat L=(\widehat L\widehat B)^*$, their contribution
to the other term of the commutator is $Y^*$. Thus
\[
 \partial_x B=[L,B]+Y+Y^* .
\]
Since $[L,P]=LP+(LP)^*$ and $H=B+uP$, it follows that
\[
 \partial_x H=[L,H]+Z+Z^*,\qquad Z=Y-uLP=ZP.
\]
Only the first and last columns of $Z$ can be nonzero.

\step{Uniform control of the boundary columns}
Let $M=q_j$, where $j=n$ or $n-1$. By \eqref{eq:best} the
frequency $\alpha$ satisfies the separation hypothesis of
Lemma~\ref{lem:compare} for the denominator $M$. Since
$|c_l|=\pi/|\widehat b_l(\alpha)|$, the same sum as in
\eqref{eq:squares} gives
\[
 \sum_{l=1}^{M-1}|c_l|^2\le\pi^2 M^2 .
\]
In the extended matrix the largest possible index $l$ is
$\lfloor(M+1)/2\rfloor\le M-1$, and each $|c_l|$ occurs at most
twice in a column. Thus $\|a_-\|,\|a_+\|\le CM$ and
$\|LP\|_{\HS}^2=\|Le_0\|^2+\|Le_{M-1}\|^2\le CM^2$.

For either length, $\|M\alpha\|_{\T}<1/q_n$. As in the proof of
Proposition~\ref{prop:nested}, the bounds in \eqref{eq:family} imply
\[
 |b_0|\le 2\pi/q_n,\qquad |b_M|\le 4\pi/q_n,\qquad
 |u|\le\Gamma_0/q_n .
\]
The factor $M$ in the column estimates is therefore compensated by
the size of the boundary coefficients. More precisely,
\[
 \|Z\|_{\HS}
 \le |b_0|\|a_-\|+|b_M|\|a_+\|+|u|\|LP\|_{\HS}
 \le C M/q_n\le C .
\]
This proves \eqref{eq:residual}.

\section{A weighted periodic cotangent estimate}\label{sec:cot}

We prove Lemma~\ref{lem:cot} for $q\ge2$, using the weight
$\Lambda_i$ in \eqref{eq:lambda}. Multiplication by $p$ permutes the
residues modulo $q$ and turns the unweighted matrix into an ordinary
periodic convolution. To retain some of this cancellation in the
presence of the weights, we average at the denominators of the reversed
continued fraction. Two different bounds are needed. On a short
rectangle we use the operator norm for a constant weight and absolute
sums of differences of kernels for a varying weight.

\subsection{Distribution of short intervals after permutation}
Since $q=q_i\ge2$, we have $i\ge1$. Put
\[
 \omega=(-1)^{i-1}q_{i-1}/q .
\]
The determinant identity $p_iq_{i-1}-p_{i-1}q_i=(-1)^{i-1}$ gives
$p\omega\equiv1/q\pmod1$. Successive use of the denominator recurrence
gives $|\omega|=[0;a_i,a_{i-1},\ldots,a_1]$. Use this finite expansion
even if its last digit equals one. Denote the set of convergent
denominators by $\mathcal J$, starting at 1 and ending at $q$.
If 1 occurs twice, keep its second occurrence. Write $J^+$ for the
successor of $J<q$. The signed convergents satisfy
\begin{equation}\label{eq:rev}
 \left|\omega-\frac{P_J}{J}\right|\le\frac1{JJ^+}\quad(J<q),
 \qquad \omega=P_q/q .
\end{equation}
Here and below sums indexed by $J<q$ are over $\mathcal J$. We first
record the estimate
\begin{equation}\label{eq:D}
 \sum_{J<q}\frac{\log(2J^+)}{\sqrt J}\le C\Lambda_i .
\end{equation}
Temporarily keep a repeated 1 and call the denominators
$H_0,\ldots,H_i$. We have $H_j\ge2^{(j-1)/2}$ since
$H_{j+2}\ge2H_j$, and $H_{j+1}\le(1+a_{i-j})H_j$.
It follows from $\log(2t)\le Ct^{1/4}$ for $t\ge1$ that
\[
 \begin{aligned}
 \sum_{j=0}^{i-1}\frac{\log(2H_{j+1})}{\sqrt{H_j}}
 &\le C\sum_{j=0}^{i-1}H_j^{-1/4}
   +C\sum_{j=0}^{i-1}\vartheta^j\log(1+a_{i-j})\\
 &\le C+C\vartheta^{-1}\sum_{\ell=0}^{i-1}
             \vartheta^{i-\ell}\log(1+a_{\ell+1})\le C\Lambda_i .
 \end{aligned}
\]
Dropping the first of two equal denominators only deletes a nonnegative
term. This proves \eqref{eq:D}.

On $\Z/q\Z$ use counting measure. In this appendix $|I|$ denotes the
number of sites in an integer interval $I$. For $|I|\le q$ let
$pI=\{pu\bmod q:u\in I\}$ and put
\[
 A_J f(r)=\frac1J\sum_{l=0}^{J-1}f(r+l).
\]
For every such $I$,
\begin{equation}\label{eq:gridavg}
 \left\|A_J\one_{pI}-|I|/q\right\|_\infty\le C/J.
\end{equation}
Indeed, for $I=[b,b+|I|)$ the condition $r+l\in pI$ amounts to
$(r+l)\omega$ modulo one lying in the half-open arc with initial point
$b/q$ and length $|I|/q$. Keep the initial point $r\omega$ of the orbit
fixed and replace the step $\omega$ by $P_J/J$. By \eqref{eq:rev}
the displacement is at most $1/J$ at each of the $J$ points.
The new points form an equally spaced grid. Its count in the arc differs
from $J|I|/q$ by at most one, and only a bounded number of points are
within $1/J$ of the two endpoints. Division by $J$ gives \eqref{eq:gridavg}.
For $J=q$ the count is exact.

\subsection{The unweighted kernel}
Write $|r|_q=\min_{l\in\Z}|r-lq|$ and define the real convolution kernel
\[
 k(0)=0,\qquad k(r)=q^{-1}\cot(\pi r/q)\quad(r\ne0),\qquad
 Kf(r)=\sum_{s\in\Z/q\Z} k(r-s)f(s).
\]
We use
\begin{equation}\label{eq:cotbase}
 \|K\|_{2\to2}\le C,\qquad
 \|k(\cdot+l)-k\|_1\le C\log(2+|l|_q).
\end{equation}
Here is a direct proof of the first estimate. We have
$|k(r)|\le C/(1+|r|_q)$, hence $(K^*K)_{00}=\sum_r|k(r)|^2\le C$.
For $d\ne0$ modulo $q$ the off-diagonal entries are
\[
 (K^*K)_{0d}
 =q^{-2}\sum_{r\ne0,d}\cot(\pi r/q)\cot(\pi(r-d)/q)
 =q^{-2}\big(2\cot^2(\pi d/q)-(q-2)\big).
\]
To verify the last equality, use
$\cot x\cot y=\cot(y-x)(\cot x-\cot y)-1$. The two cotangent sums
over $r\ne0,d$ are $-\cot(\pi d/q)$ and $\cot(\pi d/q)$, respectively,
by oddness. Thus $|(K^*K)_{0d}|\le C/|d|_q^2+1/q$. Translation
invariance gives bounded absolute row and column sums, so the Schur
test proves $\|K\|^2\le C$.

For the second estimate let $a=|l|_q\ge1$, the case $a=0$ being
immediate. On $|r|_q\le2a$ sum the two absolute values separately.
The translated indices have distance at most $3a$ from zero, so the
result is $O(\log(2+a))$. For $|r|_q>2a$ the shorter translation
stays at distance at least $|r|_q/2$ from the singularity. The derivative
of $q^{-1}\cot(\pi t/q)$ along it gives a bound $Ca/|r|_q^2$ for
each difference. The remaining sum is $O(1)$.

\subsection{Successive averages}
For $J\in\mathcal J$ define
\[
 M_J=\prod_{\substack{H\in\mathcal J\\H\le J}}A_H,\qquad
 k_J=M_J^*M_Jk,\qquad T_J(u,v)=k_J(p(u-v)).
\]
All the averages and their adjoints commute, preserve nonnegativity,
and act contractively on $\ell^1,\ell^2,\ell^\infty$. In particular
$k_1=k$, and $k_q=0$ because $A_q$ averages a full period and $k$ has
zero mean. The convolution with kernel $k_J$ is $M_J^* K M_J$.

\step{Operator norm on a short rectangle}
For two intervals with $|I|,|H|\le\min(q,3q/J)$ we claim
\begin{equation}\label{eq:local}
 \|T_J[I,H]\|\le C/J .
\end{equation}
If $f$ is supported on $pI$, Cauchy--Schwarz and \eqref{eq:gridavg} give
\[
 |A_J f|^2\le(A_J\one_{pI}) A_J(|f|^2)\le(C/J) A_J(|f|^2).
\]
Summing in the residue variable and using contraction of the remaining
factors gives $\|M_Jf\|_2\le C J^{-1/2}\|f\|_2$. The same bound holds
for $g$ supported on $pH$. Multiplication by $p$ identifies the desired
restriction with the submatrix of $M_J^* K M_J$ on $pI$ and $pH$.
Applying \eqref{eq:cotbase} to
$\langle M_Jf,K M_Jg\rangle$ gives \eqref{eq:local}.

\step{Differences of adjacent averages}
For $J<q$ put $d_J=k_J-k_{J^+}$ and $L_J=\log(2J^+)$. Keeping all
earlier averages in the product gives the factorization
\[
 d_J=M_J^*M_J e_J,\qquad e_J=k-A_{J^+}^*A_{J^+}k .
\]
In fact,
\[
 e_J=\sum_{|l|<J^+}\frac{J^+-|l|}{(J^+)^2}
              \big(k-k(\cdot+l)\big).
\]
The coefficients are nonnegative and sum to one.
It follows that $e_J$ has zero sum and
$\|d_J\|_1\le\|e_J\|_1\le C L_J$ by \eqref{eq:cotbase}.
For $|I|\le q$ the signed sum satisfies
\[
 \left|\sum_{u\in I}d_J(pu)\right|
 =\left|\left\langle e_J,M_J^*M_J
       (\one_{pI}-|I|/q)\right\rangle\right|\le C L_J/J .
\]
In fact $M_J^*M_J$ contains $A_J$, to which we apply
\eqref{eq:gridavg}, and all other factors contract $\ell^\infty$.
For $|I|\le\min(q,3q/J)$ we also have
$\|A_J\one_{pI}\|_\infty\le C/J$. Positivity of the averages gives
the stronger local absolute sum estimate
\begin{equation}\label{eq:bandsum}
 \sum_{u\in I}|d_J(pu)|
 \le\langle |e_J|,M_J^*M_J\one_{pI}\rangle\le C L_J/J .
\end{equation}
The restriction on the length in \eqref{eq:bandsum} is used below
when the weights vary within a block.

\subsection{Oscillations and the weighted estimate}
\begin{proof}[Proof of Lemma~\ref{lem:cot}]
Put $F_m^{(J)}=\sum_{k=1}^m d_J(pk)$. Telescoping from $k_1=k$ to
$k_q=0$ gives $F_m=\sum_{J<q}F_m^{(J)}$. By the signed sum estimate above,
the oscillation of $F^{(J)}$ on any interval is at most $CL_J/J$,
since full periods contribute zero to the sum of $d_J$. On $[0,2q)$
its total variation is at most $2\|d_J\|_1\le CL_J$. Thus, for any
$R$ disjoint intervals in this range,
\[
 \sum_{\nu=1}^R\osc_{I_\nu}F^{(J)}
 \le CL_J\min(R/J,1)\le C\sqrt R\,\frac{L_J}{\sqrt J}.
\]
Sum in $J$ using \eqref{eq:D}. Taking $R=1$ on the whole interval
and using $F_0=0$ gives the supremum bound as well. This proves the
first assertion.

\step{Nested partitions}
Extend the weights by zero outside their required index intervals,
and enlarge each row and column interval to $q$ consecutive sites.
The original matrix is a compression. Write $W(u,v)=a_{u-v}b_{u+v}$
and use $\circ$ for entrywise multiplication. We seek the norm of
$T_1\circ W$. Put $R_J=2^{\lfloor\log_2 J\rfloor}$, so
$J/2<R_J\le J$. Divide each half-open real interval of length $q$
representing the rows or columns into $R_J$ equal half-open parts
and take the integer points. The partitions are nested. Every part
has either $\lfloor q/R_J\rfloor$ or $\lceil q/R_J\rceil$ sites,
hence at most $\min(q,3q/J)$ sites.

In each rectangle $B=I\times H$ use the value of $W$ at its upper
left corner to define a constant approximation $W_J$. Write
$\omega_B=\sup_{z,z'\in B}|W(z)-W(z')|$. Boundedness of the two
weights gives
\[
 \omega_B\le C\big(\osc_{I-H}a+\osc_{I+H}b\big).
\]
For a fixed row block $I$ separate the column blocks into odd and
even indices. Between two successive members of the same class
there is at least one complete column block with at least $|I|-1$
sites. Thus the first site of the later member exceeds the last site
of the earlier one by at least $|I|$. Since $I$ has diameter $|I|-1$,
the sum intervals $I+H$ are disjoint within each class, and so are
the difference intervals $I-H$. Applying \eqref{eq:osc} to each class
and interchanging rows and columns proves
\begin{equation}\label{eq:blockosc}
 \sum_H\omega_{I\times H}\le C\sqrt{R_J},\qquad
 \sum_I\omega_{I\times H}\le C\sqrt{R_J}.
\end{equation}

\step{An exact decomposition}
Set $\mathcal E_J=T_J\circ(W-W_J)$. Subtract consecutive terms
and use $\mathcal E_q=0$ to obtain
\begin{equation}\label{eq:freeze}
 \begin{aligned}
 T_1\circ W&=T_1\circ W_1+\sum_{J<q}(X_J+Y_J),\\
 X_J&=(T_J-T_{J^+})\circ(W-W_J),\\
 Y_J&=T_{J^+}\circ(W_{J^+}-W_J).
 \end{aligned}
\end{equation}
Here $W_1$ is constant, and \eqref{eq:local} gives
$\|T_1\circ W_1\|\le C$. The two error terms require different uses
of the local estimates.

On a coarse block $B=I\times H$, every absolute row sum of $X_J$
is bounded by
\[
 \omega_B\sum_{v\in H}|d_J(p(u-v))|\le C\omega_B L_J/J
\]
by \eqref{eq:bandsum}, since $u-H$ is a short integer interval.
The column bound is the same. Summing over the other blocks with
\eqref{eq:blockosc} and applying the Schur test gives
\[
 \|X_J\|\le CL_J\sqrt{R_J}/J\le CL_J/\sqrt J.
\]

For $Y_J$ the weight difference is constant on each fine block
$B'\subseteq B$ and its modulus is bounded by $\omega_B$.
By \eqref{eq:local} at scale $J^+$ the norm of that fine block is
at most $C\omega_B/J^+$. Fix a fine row block $I'\subseteq I$.
Every coarse column block contains exactly $R_{J^+}/R_J$ fine
column blocks. Consequently
\[
 \begin{aligned}
 \sum_{H'}\|Y_J[I',H']\|
 &\le\frac C{J^+}\frac{R_{J^+}}{R_J}
           \sum_H\omega_{I\times H}\\
 &\le C\frac{R_{J^+}}{J^+}\frac1{\sqrt{R_J}}\le C/\sqrt J .
 \end{aligned}
\]
In particular the estimate is uniform even when $J^+/J$ is large.
The same argument applies to fine column blocks. For a block matrix
$S=(S_{ab})$, the triangle inequality
$\|(Sv)_a\|\le\sum_b\|S_{ab}\|\|v_b\|$ bounds its norm by the
scalar matrix norm of $(\|S_{ab}\|)_{a,b}$. Applying the Schur test
to this scalar matrix gives $\|Y_J\|\le C/\sqrt J$.

Finally \eqref{eq:freeze} and \eqref{eq:D} imply
\[
 \|T_1\circ W\|\le C+C\sum_{J<q}\frac{\log(2J^+)}{\sqrt J}
 \le C\Lambda_i .
\]
Since $T_1(u,v)=t(u-v)$, this proves \eqref{eq:mat}.
\end{proof}


\hypersetup{urlcolor=navy}

\end{document}